\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Tensor minima, sharp recovery of principal blocks and planar price gaps}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont Tensor minima, sharp recovery of principal blocks\\and planar price gaps}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 31 December 2026}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\val}{v_f}
\newcommand{\bits}{h_f}
\newcommand{\base}{b_{r,m}}
\newcommand{\ceiling}{\overline b_{r,m}}
\newcommand{\e}{\mathrm e}
\newcommand{\colt}{\mathcal T}

\begin{document}
\maketitle
\begin{abstract}
Encode a complex matrix in a tensor by placing each column on
the third factor and its label on the first two. Normalize a label shared
by those two factors to have value $q^\alpha$ for $q$ choices, where
$0<\alpha<1$. The minimum over multiplicative local evaluations is
$\max_{u\in B(\mathcal M)}\sum_j u_j^{1-\alpha}$ on the column matroid base polytope.
For nonempty lists without zero columns, work of Alman, Li and
Pratt and of Sakabe, Do\u{g}an and Walter gives the quantum value
when one label weight vanishes. Our lower bound holds for every
local evaluation in the class. The singleton quantum functionals
of Christandl, Vrana and Zuiddam attain the minimum for every split
of the label weight. We give a finite-dimensional proof of the
properties of these functionals that yield attainment.

Sample this minimum at $\alpha=1-s$. For lists with at most $k$
positive principal blocks, exact values at any $2k$ distinct positions
$s\in(0,1)$ determine the block sizes and rank increments.
This count is sharp for fixed rational positions when list size is
unrestricted. For each rational position we find the first size at which
different block data can give the same value. At $\alpha=2/3$ one
value suffices for lists of up to seven columns. The first collision
occurs at eight. One explicit irrational position suffices for all
finite lists.

On the spectral plane of \emph{Arithmetic tensor geometry}, a local
Walsh transformation and a pair of intersecting lines give the
price of a character table. We use this to construct
arbitrarily close rational realizations of the same uniform oriented
matroid. At $2^{64a}$ rows and $2^{65a}$ columns, $a\ge39$ integral,
the infimum planar price after perturbation exceeds the supremum
local price before it by more than $0.15a-5.8$ and at most $a/2$ bits.
For each $a$, the same rational pencil $A+\lambda V$ satisfies these
price bounds for every nonzero complex $\lambda$ and every nonempty
family of spectral systems paired with ordered unit equilateral triangles.
The same bounds hold for two planar prices with independent
choices of system and triangle before and after perturbation.
\end{abstract}

\section{What the matroid determines}\label{sec:setup}

Independent sets of columns give a matroid. The coordinates specify
a realization. How much of each survives in a tensor value?
We first minimize over local evaluations and ask how many values
of the resulting curve determine the numerical principal block data.
We then fix the value of a shared label and ask what changes when
the evaluation must extend to the whole plane.

\subsection{Local evaluations}\label{sec:prices}
For a finite list $Z=(z_j)_{j\in E}$ of complex columns, including
possible zero and parallel columns, put
\begin{equation}\label{eq:tensor}
  \colt(Z)=\sum_{j\in E} e_j\otimes e_j\otimes z_j,\qquad
  \colt(Z)_{xyi}=\mathbf 1_{x=y} Z_{ix}.
\end{equation}
For $0<\alpha<1$, consider real-valued evaluations $f$ on finite
complex three-way arrays satisfying the following rules.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item Independent linear maps on the three factors cannot increase $f$.
\item For direct sums on disjoint coordinates in each factor,
$f(X\oplus Y)=f(X)+f(Y)$.
\item For a finite label set $I$, call
$E_I=\sum_{i\in I}e_i\otimes e_i\otimes 1$ the \emph{wire} shared
by the two label factors. Its third factor is one-dimensional.
We require $f(E_I)=|I|^\alpha$, including $I=\varnothing$.
\end{enumerate}
Write $\mathcal L_\alpha^\times$ for the evaluations satisfying these
rules and multiplicativity, $f(X\otimes Y)=f(X)f(Y)$, with the
two coordinates at each factor grouped together. We reserve
$\mathcal L$ for the three rules at $\alpha=2/3$, with no
multiplicativity requirement.

\subsection{The minimum and the information it retains}\label{sec:statement}
The column matroid $\mathcal M$ has as bases the index sets of bases of
the column span. Write $B(\mathcal M)$ for the convex hull of their
indicator vectors. To form the principal partition, remove the
zero columns and take the largest set of maximum density
(size divided by rank). Repeat on the remaining columns modulo
its span. Write $m_h,r_h$ for the size and rank increment of
each resulting block. We refer to these as the positive blocks.

\begin{theorem}[Matroid minimum]\label{thm:minimum}
Put $\beta=1-\alpha$. For any $x,y\ge0$ with $x+y=\alpha$, the
singleton quantum functional $Q_\theta$ of \cite{CVZ} with
$\theta=(x,y,\beta)$ belongs to $\mathcal L_\alpha^\times$ and satisfies
\begin{equation}\label{eq:minimum}
 F_Z(\alpha):=\min_{f\in\mathcal L_\alpha^\times} f(\colt(Z))
 = Q_\theta(\colt(Z))
 = \max_{u\in B(\mathcal M)}\sum_{j\in E} u_j^\beta
 = \sum_h m_h^\alpha r_h^\beta .
\end{equation}
If all columns are zero the last sum is empty.
\end{theorem}

In the edge case $xy=0$, the quantum value for a nonempty list
of nonzero columns also follows by combining the formula of
Alman, Li and Pratt with a theorem of Sakabe, Do\u{g}an and Walter
(Section~\ref{sec:edge}). Here we fix only the wire exponent,
bound every $f\in\mathcal L_\alpha^\times$ from below and obtain
equality for every split of the label weight.
A single triangular support from a random basis serves both
the lower bound by copying and the upper bound by entropy.
Appendix~\ref{sec:cvz-proof} proves the properties of the singleton
functional used here. The recovery argument uses the numerical
formula and is independent of the planar results.

A sample at position $0<s<1$ is the exact value $G_Z(s)=F_Z(1-s)$.
We also allow $s=0,1$ by continuous extension
(Section~\ref{sec:zeros}). The data to recover are the pairs
$(m_h,r_h)$ in decreasing order of density. The formula records
neither label names nor the number of zero columns.

\begin{theorem}[Sharp recovery]\label{thm:recovery}
\leavevmode
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{3pt}
\item Let $k$ be a nonnegative integer. Among lists with at most $k$
positive blocks, the values of $G_Z$ at any $2k$ distinct positions
in $[0,1]$ determine the data. For any smaller set of fixed rational
positions in $[0,1]$, there exist two rational lists with identical
samples there but different block data. Each has exactly $k$
positive blocks and no zero columns.
\item Fix coprime integers $0<h<q$. Among lists of at most $M$
columns each, with no restriction on the number of blocks, the
single value $G_Z(h/q)=F_Z(1-h/q)$ determines the data if and only if
\[
   M<M_{h,q}:=\min\!\left\{2^q,\,
   3^h\left\lceil\frac{3^{q-h}}{2^h}\right\rceil\right\}.
\]
\item Outside a countable exceptional set, a single position in
$(0,1)$ works simultaneously for all finite lists. One such position is
\[
   s_*=\sum_{j\ge0}\frac1{q_j},\qquad
   q_0=4,\qquad q_{j+1}=2^{2^{q_j}} .
\]
\end{enumerate}
\end{theorem}

Part~(i) counts fixed positions with no bound on the number of columns.
Part~(ii) fixes one position and asks how many columns we can allow.
At $s=1/3$, corresponding to $\alpha=2/3$, the sample determines the
data for lists of up to seven columns. The first collision occurs at
eight. Part~(iii) bounds neither the number of blocks nor the number
of columns. The proof in Section~\ref{sec:recovery} uses integrality
of both parameters of a block to control coincidences between curves.
No stability under errors in the samples is asserted.

\subsection{Prices on the plane}\label{sec:planar}
Fix a unit equilateral triangle in the Euclidean plane, with the
column at one vertex and its two labels at the others. Let $\mathcal H$
be the family of compatible ordinary complex spectral systems on the
\emph{whole plane}, normalized to give each binary wire its length.
We recall the general normalization and existence result of
\cite[Theorem~1.1]{ATG}. Appendix~\ref{sec:sites} describes the
placement laws and derives the cases needed here, namely triangles
and one rectangle.
For a finite nonempty set $S$ of points write $w(S)$ for the
semiperimeter of its convex hull, using the length for a segment
and zero for a point.

For $w(S)>0$, each system $H\in\mathcal H$ assigns to $S$ a
nonnegative spectral point $f_S$. The price of a nonzero tensor $X$
in bits is $w(S)\log_2 f_S(X)$. The evaluation $f_S$ vanishes at zero.
It is multiplicative on tensor products grouped at each point, additive
on direct sums with separate blocks at every point, and monotone
under independent linear maps. The price is unchanged by trivial legs.
An index of size $q\ge1$ shared at the points of $\varnothing\ne I\subseteq S$
has price $w(I)\log_2 q$. For $\colt(Z)\ne0$ let $h_H(Z)$ be its
price in system $H$ on the fixed triangle. Write $h_{H,\tau}(Z)$
to specify an ordered unit equilateral triangle $\tau=(x,y,z)$,
with the labels at $x,y$ and the column at $z$.

Put $c=3/2$, the semiperimeter of the triangle. For $f\in\mathcal L$ write
\begin{equation}\label{eq:bits}
  \val(Z)=f(\colt(Z)),\qquad
  \bits(Z)=c\log_2\val(Z)\quad\text{when }\val(Z)>0 .
\end{equation}
Restricting $H\in\mathcal H$ to the fixed triangle gives a normalized
evaluation $f\in\mathcal L$ with $h_H(Z)=\bits(Z)$ for $\colt(Z)\ne0$.
The wire exponent $2/3$ gives the bit price $\log_2|I|$ for a
nonempty unit wire. All logarithms below are binary except $\ln$.

For nonzero lists the minimum bit price over the multiplicative
members of $\mathcal L$ is $c\log_2 F_Z(2/3)$.

Fix integers $1\le r\le m$. Call an $r\times m$ matrix $Z$ \emph{uniform}
if $\det Z_e\ne0$ for every injection $e:[r]\hookrightarrow[m]$, where
$Z_e$ lists the columns in the order $e(1),\ldots,e(r)$. We say that
real matrices $A,B$ have the same labelled orientation if
\begin{equation}\label{eq:sign}
  \det A_e\,\det B_e>0\qquad\text{for all }e .
\end{equation}
Thus we keep the same representative of the chirotope, with the labels
fixed throughout. For rational inputs we take signs over $\R$ and evaluate tensors over $\C$.
In either extension each minor is the image of the rational determinant,
since a field embedding commutes with the determinant. Thus uniformity
is equivalent over all three fields.

\begin{theorem}[Uniform separation]\label{thm:main}
For each integer $a\ge39$ put $r=2^{64a}$ and $m=2^{65a}$.
There are rational $r\times m$ matrices $A,V$, with $A$ uniform,
such that for every $\lambda\in\C^\times$ and every nonempty subfamily
$\mathcal P\subseteq\mathcal H$,
\begin{equation}\label{eq:separate}
  0.15a-5.8 <
  \inf_{H\in\mathcal P} h_H(A+\lambda V) -
  \sup_{f\in\mathcal L} h_f(A)\le a/2 .
\end{equation}
The same bounds hold when the infimum is taken over any nonempty
family of pairs $(H,\tau)$, using $h_{H,\tau}$ for each pair.
Moreover, for any two such pairs $(H,\tau)$ and $(G,\sigma)$,
\begin{equation}\label{eq:individual}
  0.15a-5.8<h_{H,\tau}(A+\lambda V)-h_{G,\sigma}(A)\le a/2 .
\end{equation}
Thus the gap exceeds any prescribed $K>0$ for all sufficiently
large $a$. For $a=64$, the sharper lower bound $J(g_{64})$ in
Section~\ref{sec:amplify} gives a gap of more than five bits.
For any seminorm $N$ and $\varepsilon>0$ there exists $\delta>0$ such that
for every real $0\le u<\delta$, the matrix $A+uV$ has the same strict
signs as $A$ and $N(uV)<\varepsilon$. Thus each rational $0<\lambda<\delta$ gives a rational
uniform realization $B=A+\lambda V$ with the entire segment inside this
neighborhood.
\end{theorem}

The extension to variable triangles follows by pulling each system
back to the fixed triangle, as in Appendix~\ref{sec:sites}.
The lower bound holds in particular for the price increase in
any single planar system. We may take $\mathcal P=\mathcal H$ or
let $\mathcal P$ depend on $\lambda$. The supremum includes the equal-weight
quantum functional, which has no planar extension
by Corollary~\ref{cor:no-extension}.
Write $L=\log_2(m/r)$ and $R=8r$. We use the quantities
\begin{equation}\label{eq:params}
  d=1+\left\lceil\frac{L+4}{3}\right\rceil,\quad
  \base=\log_2m+\tfrac12\log_2r,\quad
  \ceiling=\base+c+\log_2d.
\end{equation}

On uniform matrices every planar price is at least the benchmark
$\base$, the bit price corresponding to the geometric mean of $m,m,r$.
The equal-weight quantum price equals $\base$.

At $A+\lambda V$ the upper bound $c\log_2 m$ needs no uniformity
(Section~\ref{sec:benchmark}). Subtracting $\base$ gives the upper
bound $L/2=a/2$ on the gap.
The dimensions are large even at $a=39$. Our aim is the order
of growth in $L$, with one choice of matrices working for all the
evaluations. Every $r$-subset of labels is a basis at both rational
realizations, so Theorem~\ref{thm:minimum} gives identical
local minimum curves.

\paragraph{How the gap arises.}
In Section~\ref{sec:walsh} we compute a rectangle price by moving
indices along two intersecting lines and interchanging the endpoints
with local Walsh maps. The resulting comparison gives a gain of more
than $0.18088$ bits over the benchmark for a list of two bases. This
one-copy estimate falls short of the threshold in
Theorem~\ref{thm:transfer}. We therefore take tensor powers only
of the direction. At the enlarged dimensions the gain multiplies by $a$, while
building the starting realization afresh costs only $c+\log_2 d$
above the benchmark. We first establish the low price and the
perturbation estimate. Section~\ref{sec:amplify} combines them with
the Walsh calculation.

The example in \cite[p.~3]{ATG} separates tensors with identical
flattening ranks. Wang \cite[Propositions~2.1 and~2.3, Theorem~2.4]{counting}
also matches pairwise marginals for a pair of counting tensors.
Here we impose the column form \eqref{eq:tensor} and keep every sign
in \eqref{eq:sign} along a short real segment.

\section{Reading the principal partition from a mixture of bases}\label{sec:flag}

We now prove Theorem~\ref{thm:minimum}. Write $\rho(S)$ for the rank
of the columns in $S\subseteq E$. We keep all labels, including those
of zero columns. For background on principal partitions see
\cite[Theorem~4.1 and Lemma~4.2]{Soto}, and on uniform density see
\cite[Theorem~1.1]{DM}.

The last equality in \eqref{eq:minimum} also follows from Arkhipov
and Kolmogorov \cite[Theorem~3.1 and the discussion on p.~10]{AK}.
Apply their result on ideal loads with the convex function
$\varphi(s)=-s^\beta$. For a nonempty loopless matroid, the
description they attribute to Fujishige assigns load $r_h/m_h$
on each principal block. We give a basis exchange proof to obtain
coordinates for both tensor estimates.

\subsection{Basis exchange and the support}\label{sec:exchange}
A point $u$ of $B(\mathcal M)$ is the vector of inclusion probabilities for a
random basis. Choose a probability distribution $(p_D)_D$ on bases
maximizing
\begin{equation}\label{eq:objective}
 C=\sum_j u_j^\beta,\qquad u_j=\sum_{D\ni j}p_D .
\end{equation}
Such a distribution exists by continuity on a finite simplex. The
all-zero list has the empty basis. Call a basis $B$ active if $p_B>0$.

For each basis $B$, take coordinate functionals $\ell_i^B$ for
$i\in B$, extended from the column span to the ambient space.
Write $W^B_{ij}=\ell_i^B(z_j)$ and pad rows outside $B$ with zeros.
Thus $W^B_{ij}=\mathbf1_{i=j}$ for $j\in B$ and
$z_j=\sum_{i\in B}W^B_{ij}z_i$. These two coordinate changes give
\begin{equation}\label{eq:coordinates}
 f(\colt(W^B))=f(\colt(Z))
\end{equation}
by local monotonicity. Indeed the forward map applies the
functionals and the reverse map sends $e_i$ to $z_i$.

\begin{lemma}\label{lem:triangular}
For every active $B$,
\[
 W^B_{ij}\ne0\quad\Longrightarrow\quad i\in B\quad\text{and}\quad 0<u_i\le u_j .
\]
Consequently $u_j=0$ precisely for the zero columns.
\end{lemma}
\begin{proof}
If $i\in B$, then $u_i\ge p_B>0$. Suppose $W^B_{ij}\ne0$ and
$u_i>u_j$. Then $j\notin B$, and replacing $i$ by $j$ gives a basis
$D$, by pivoting on $W^B_{ij}$. Move mass
$d=\min\{p_B,(u_i-u_j)/2\}$ from $B$ to $D$. Only $u_i,u_j$ change,
to $u_i-d,u_j+d$. Each is a strict convex combination of the original
two numbers, with the coefficients interchanged. Strict concavity of
$s^\beta$ on $[0,\infty)$ increases their contribution to
\eqref{eq:objective}, a contradiction. If $u_j=0$ the column is zero
by the coordinate expansion. A zero column occurs in no basis.
\end{proof}

\subsection{Ranks of the prefixes}\label{sec:prefix}
For real $t$ set
\[
 F_{<t}=\{j:u_j<t\},\quad F_{\le t}=\{j:u_j\le t\},\quad
 S_t=\{j:u_j=t\},\; m_t=|S_t|,\;
 r_t=\rho(F_{\le t})-\rho(F_{<t}).
\]
For any $S$, averaging $|D\cap S|\le\rho(S)$ gives
$\sum_{j\in S}u_j\le\rho(S)$. For either prefix $F$ above,
Lemma~\ref{lem:triangular} shows that every column in $F$ is spanned
by $B\cap F$ for every active $B$. Thus $|B\cap F|=\rho(F)$ and
the average is also an equality. Subtracting gives
\begin{equation}\label{eq:level}
 |B\cap S_t|=r_t=m_t t,\qquad
 C=\sum_t m_t t^\beta=\sum_t m_t^\alpha r_t^\beta .
\end{equation}
Both sums run over the distinct loads. The zero level contributes zero.

For a positive level $t$ and any subset $A$ of the remaining labels $E\setminus F_{<t}$,
\[
 t|A|\le\sum_{j\in A}u_j\le
 \rho(F_{<t}\cup A)-\rho(F_{<t}).
\]
Equality throughout holds for $S_t$. Equality in the first inequality
requires $A\subseteq S_t$. Thus in the quotient by the preceding
span the largest set of maximum density is exactly $S_t$, with
density $1/t$. Processing the positive levels in increasing order
gives the stated principal partition.

The optimal loads are independent of $\beta$.
Indeed, let $u,v$ be optimal for two exponents. For any threshold
$t$, set $P=\{j:u_j\le t\}$ and $D=\{j:v_j\le t\}$.
Prefix saturation gives
\[
  \sum_{j\in P}(u_j-v_j)\ge0\ge\sum_{j\in D}(u_j-v_j).
\]
On $P\setminus D$ the summands are negative and on $D\setminus P$
they are positive. Cancelling the common terms forces $P=D$.
If $u_j\ne v_j$, the lesser value would separate them.

\begin{corollary}\label{cor:dense}
For a nonempty list of $m$ columns of rank $r$,
$C\le m^\alpha r^\beta$, with equality precisely for uniformly
dense lists, those satisfying $\rho(A)\ge |A|r/m$ for every $A$.
\end{corollary}
\begin{proof}
The mean of the $u_j$ is $r/m$, so strict Jensen gives the bound
with equality precisely for the constant vector. A constant vector
implies the subset bounds. Conversely, if any $u_j<r/m$, the
nonempty prefix $F_{<r/m}$ has rank strictly below $|F_{<r/m}|r/m$,
contrary to uniform density. Thus all entries equal their mean.
\end{proof}

\subsection{Comparison with edge support functionals}\label{sec:edge}

For three-tensors over any field, Alman, Li and Pratt
\cite[Corollary~8.8]{ALP} express the upper support functional
of weight $(\alpha,\beta,0)$ as a sum of $n^\alpha m^\beta$
over the dimension pairs $(n,m)$ of the Harder--Narasimhan
factors of the associated Kronecker quiver representation. Over $\C$, Sakabe, Do\u{g}an
and Walter \cite[Theorem~I.1]{SDW} identify upper support
and quantum functionals for every probability weight.

For this comparison take a nonempty list of nonzero columns.
Use the column span as target and order the factors as label,
column, zero-weight label. Slicing \eqref{eq:tensor} at the last
label gives the arrows $x\mapsto x_jz_j$.
At a positive level $t$ put $P=F_{<t}$ and quotient the target
by the span of the columns in $P$. Write $R_P(U)$ for the dimension
of the sum of the arrow images of $U$ in this quotient.

\begin{proposition}\label{prop:subspace}
Every subspace $U\subseteq\C^{E\setminus P}$ satisfies
$R_P(U)\ge t\dim U$. Equality forces $U$ to be a coordinate
subspace of $\C^{S_t}$. The largest subspace giving equality
is $\C^{S_t}$ itself.
\end{proposition}
\begin{proof}
Let $J$ be the union of the coordinate supports of vectors in $U$.
The images span precisely the columns indexed by $J$ modulo the
preceding span. Thus
\[
 R_P(U)=\rho(P\cup J)-\rho(P)\ge t|J|\ge t\dim U .
\]
Equality requires $J\subseteq S_t$ by Section~\ref{sec:prefix}
and $U=\C^J$ by dimension. For $U=\C^{S_t}$ the image has
dimension $r_t=m_t t$ by \eqref{eq:level}.
\end{proof}

Filter the source by coordinate prefixes and the target by their
column spans. On each successive quotient, the proposition
gives the semistability criterion of \cite[Proposition~5.1]{ALP}.
The dimension pairs $(m_t,r_t)$ have strictly decreasing slopes
$m_t/r_t=1/t$, so this is the Harder--Narasimhan filtration
by \cite[Theorem~5.5]{ALP}. Applying \cite[Corollary~8.8]{ALP}
and \cite[Theorem~I.1]{SDW} now gives the edge quantum value $\sum_t m_t^\alpha r_t^\beta$.

The uniqueness theorem for edge spectral points
\cite[Corollary~8.7]{ALP} assumes prescribed values on matrix
multiplication tensors. In proving the lower bound in
\eqref{eq:minimum} we prescribe only $f(E_I)$ and use local
monotonicity, block additivity and multiplicativity.

\section{Interpolation and copying}\label{sec:copy}

To pass a label from the first two factors to the column factor,
we adapt the construction of \cite[Proposition~5.2]{Euclid}.
We derive the cost directly from the local rules, so the minimum
theorem is independent of the geometric results.

\begin{lemma}\label{lem:operations}
The first two evaluation rules imply
\[
 f(X+Y)\le f(X)+f(Y),\qquad f(\lambda X)=f(X)\quad(\lambda\in\C^\times).
\]
For $f\in\mathcal L$ or $f\in\mathcal L_\alpha^\times$, $f(0)=0$,
the sum bound includes every finite family, and $f(X)\ge1$ for $X\ne0$.
\end{lemma}
\begin{proof}
At each of the three factors send both blocks of the direct sum to the
same coordinates by $(u,v)\mapsto u+v$. The resulting array is $X+Y$.
Scaling one factor by $\lambda$ and then by $\lambda^{-1}$ gives both inequalities
for the second assertion. The empty wire and any zero tensor map to one another by zero maps, so
the wire rule supplies the base case for induction on the number of
summands. For nonzero $X$, project the three factors onto the coordinates
of a nonzero entry and divide one projection by that entry. This gives
a one-label wire of value one.
\end{proof}

\begin{lemma}\label{lem:diagonal}
For every $f\in\mathcal L$ or $f\in\mathcal L_\alpha^\times$ and $s\times s$ identity matrix $I_s$,
$f(\colt(I_s))=s$. A list of $s$ columns has value at most $s$.
\end{lemma}
\begin{proof}
Relabelling coordinates preserves $f$ by monotonicity in both
directions. This identifies $\colt(I_s)$ with the direct sum of $s$
one-label wires, including the empty sum for $s=0$. Applying the
list matrix to the third leg gives the list tensor, so its value
is at most $s$.
\end{proof}

\begin{lemma}[Weight slices]\label{lem:slices}
Let $f\in\mathcal L_\alpha^\times$. Give the three coordinate sets
nonnegative integer weights $A_i,B_j,C_k$. Let $X_d$ retain only
the entries of $X$ of total weight $A_i+B_j+C_k=d$.
If all total weights and $d$ are less than $M$, then
$f(X_d)\le M f(X)$. If the weight on the support is at least $d$,
then $f(X_d)\le f(X)$.
\end{lemma}
\begin{proof}
Scale the three factors diagonally by $z^{A_i},z^{B_j},z^{C_k}$.
The resulting polynomial array has coefficient $X_d$ in degree $d$.
Evaluating at $0,\ldots,M-1$ gives an invertible Vandermonde
matrix. Thus $X_d$ is a sum of $M$ local images, with each
interpolation coefficient absorbed in one map. Apply
Lemma~\ref{lem:operations}.

When every supported entry has weight at least $d$, the slice of
weight $nd$ on $X^{\otimes n}$ is exactly $X_d^{\otimes n}$.
Indeed equality in the sum of the $n$ lower bounds forces equality
in every coordinate. Choose $R$ bounding $d$ and all total weights.
Multiplicativity gives
\[
 f(X_d)^n\le (nR+1) f(X)^n .
\]
We use twice the fact that for $x,y\ge0$, a bound
$x^n\le(c_1 n+c_2)y^n$ for all positive integers $n$ implies $x\le y$.
Otherwise division by $x^n$ would give an upper bound on $1$
tending to zero.
\end{proof}

\begin{lemma}[Copying a label]\label{lem:copy}
Let $q\ge1$ and let the first two factors of $X$ separately
determine a common label $h\in\{0,\ldots,q-1\}$ on its support.
Appending $h$ as a basis index in the third factor gives $X'$ with
\begin{equation}\label{eq:copy}
  f(X')\le q^\beta f(X)\qquad(f\in\mathcal L_\alpha^\times).
\end{equation}
\end{lemma}
\begin{proof}
We aim to produce $X'$ together with an independent $q$-valued
wire. Its value $q^\alpha$ will offset part of the interpolation
cost. Append fresh indices $v,w,g$ in the same range to the three
factors, respectively, repeating every coefficient for every
choice. These are local maps. To copy $h$ while retaining a
second independent label at the first two factors, first keep
\[
   g+v=h+w .
\]
This is the slice of weight $2q$ for weights $q-h+v,q-w,g$,
whose total is less than $4q$. Its value is at most $4q f(X)$.
On this slice the next weights are
\[
 q^2-h^2+2hv,\qquad 2(q^2-hw),\qquad g^2 .
\]
Each of the first two factors determines $h$ separately, so
these weights are local. Substituting $v-w=h-g$ gives total weight
$3q^2+(g-h)^2$. Lemma~\ref{lem:slices} lets us keep weight $3q^2$
at no further cost. This forces $g=h$ and $v=w$, with $v$ free.
The output is $X'\otimes E_{[q]}$ up to relabelling, giving
$f(X')q^\alpha\le4q f(X)$.

Apply this construction to $X^{\otimes n}$, encoding the entire
word of labels by a single integer in $\{0,\ldots,q^n-1\}$.
Decoding at the third factor gives $(X')^{\otimes n}$ up to
relabelling. Thus $f(X')^n\le4(q^\beta f(X))^n$, proving
\eqref{eq:copy}.
\end{proof}

\section{The two tensor bounds}\label{sec:decode}
Fix an active basis $B$ and put $W=W^B$. With rows and columns
ordered by increasing $u$, the matrix is block upper triangular.
Figure~\ref{fig:levels} shows the two uses of this support.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \x in {0,5.25} {
  \draw[step=0.85] (\x,0) ++(0,0) rectangle ++(2.55,2.55);
  \foreach \i in {0,1,2} {
    \fill[black!13] (\x+0.85*\i,1.7-0.85*\i) rectangle ++(.85,.85);
    \node at (\x+.425+.85*\i,2.125-.85*\i) {$W_{\the\numexpr\i+1\relax}$};
    \node at (\x+.425+.85*\i,2.87) {$t_{\the\numexpr\i+1\relax}$};
  }
  \foreach \i in {1,2} {
    \draw (\x+.85*\i,0)--++(0,2.55) (\x,.85*\i)--++(2.55,0);
  }
  \foreach \i/\j in {.425/1.275,.425/.425,1.275/.425}{
    \node at (\x+\i,\j) {$0$};
  }
}
\foreach \i/\j in {1.275/2.125,2.125/2.125,2.125/1.275}{
  \node at (\i,\j) {$*$};
  \node at (5.25+\i,\j) {$0$};
}
\foreach \i in {0,1,2}{
  \node at (-.4,2.125-.85*\i) {$t_{\the\numexpr\i+1\relax}$};
  \draw[->] (7.95,2.125-.85*\i)--++(.95,0)
    node[right] {$m_{\the\numexpr\i+1\relax}t_{\the\numexpr\i+1\relax}^{\beta}$};
}
\draw[->,thick] (2.8,1.275)--(5,1.275) node[midway,above] {min. slice};
\node at (1.275,-.43) {support for entropy};
\node at (6.525,-.43) {separate levels};
\node at (9.65,-.43) {lower bounds};
\end{tikzpicture}
\caption{Three positive levels $t_1<t_2<t_3$ illustrate the argument.
Subscripts $h$ refer to $t_h$, and stars denote unrestricted blocks.
The middle arrow retains $u_i=u_j$ by a minimum weight slice. The right arrows use covers by
independent sets on each diagonal block. For entropy we keep the
stars and use $u_i\le u_j$ on every allowed entry.}
\label{fig:levels}
\end{figure}

\subsection{Removing the blocks above the diagonal}\label{sec:grade}
Take $f\in\mathcal L_\alpha^\times$. Write $s(j)$ for the number
of labels with load strictly smaller than $u_j$. Use weights
$s(j)$ on the first label factor, zero on the second and
$|E|-s(i)$ on the rows. On the support the total is at least
$|E|$ by Lemma~\ref{lem:triangular}. Equality holds exactly when
$u_i=u_j$, since $s$ strictly increases between distinct levels.
By Lemma~\ref{lem:slices} retaining these entries cannot increase
the value. Compare the triangular scaling in \cite[Figure~3]{FFT}.

Write $W_t$ for the matrix keeping only rows and columns of level
$t$ and setting everything else to zero. The surviving blocks use
disjoint coordinates on every leg, so
\begin{equation}\label{eq:grade}
 f(\colt(Z))\ge\sum_t f(\colt(W_t)).
\end{equation}
Explicitly, split each leg by its level, padding each copy with
zeros. This local map produces a direct sum, to which additivity
applies.

\subsection{Covering a level}\label{sec:cover}
For any active $D$, the columns of $W_t$ labelled by $D\cap S_t$
are independent. Indeed for $i,j\in D\cap S_t$,
\[
 \mathbf1_{i=j}=W^D_{ij}=\sum_{a\in B} W^D_{ia}W^B_{aj}
                         =\sum_a W^D_{ia}(W_t)_{aj}.
\]
Every nonzero product forces $t=u_i\le u_a\le u_j=t$.
Thus the indicated rows of $W^D$ read out the coefficients even
after taking the slice.

Fix a positive level $t$ and integers $q,a\ge1$. Suppose $q$ active
bases, counted with repetitions, cover each label of $S_t$ at least
$a$ times. Tensor $\colt(W_t)$ with $E_{[a]}$ and retain the labels
$(j,h)\in S_t\times[a]$. For each $j$, assign its $a$ copies to
distinct occurrences of bases containing $j$. Both label legs can
append the assigned occurrence index by a local map. Copy this index
to the third leg using Lemma~\ref{lem:copy}. Within each occurrence
of a basis $D$, the assigned labels $j$ are distinct. The corresponding
rows of $W^D$ therefore give one linear map on that block sending
the column for each assigned pair $(j,h)$ to $e_{(j,h)}$.
The resulting diagonal has order $a m_t$, so
\begin{equation}\label{eq:cover}
 a m_t\le f(\colt(W_t))\,a^\alpha q^\beta,\qquad
 m_t(a/q)^\beta\le f(\colt(W_t)).
\end{equation}

For an integer $N\ge1$, use $\lceil Np_D\rceil$ copies of each basis
$D$. Writing $d$ for the size of the power set of $E$, the number $q$ of
copies is at most $N+d$. Each label at level $t$ occurs
at least $\lceil Nt\rceil$ times. Taking $a=\lceil Nt\rceil$ gives
$a/q\ge Nt/(N+d)$. For any $0\le s<t$ this bound
exceeds $s$ as soon as $N(t-s)>sd$. Thus
$f(\colt(W_t))\ge m_t t^\beta$. Combining
\eqref{eq:level} and \eqref{eq:grade} gives $f(\colt(Z))\ge C$.

\subsection{A matching entropy bound}\label{sec:entropy}
Use the singleton weights $\theta=(x,y,\beta)$ of
Theorem~\ref{thm:minimum}. The spectral theorem of
Christandl, Vrana and Zuiddam
\cite[Definitions~3.15--3.16, Theorems~3.19 and~3.30, Corollary~3.31]{CVZ}
applies to all singleton distributions, including zero label weights.
On nonzero arrays $Q_\theta$ is two to the supremum of the weighted
sum of marginal entropies in bits over invertible local changes of
coordinates. When the three unnormalized marginals are positive
scalar multiples of identity, the identity maps attain all three
maximal entropies $\log_2 d_i$ for the dimensions $d_i$.
The value is then $d_1^x d_2^y d_3^\beta$. A wire $E_{[s]}$ with
$s>0$ has marginals $I_s,I_s,(s)$, hence value $s^{x+y}=s^\alpha$.
The empty wire has value zero. This verifies membership in
$\mathcal L_\alpha^\times$.

If $\colt(W)=0$ the upper bound follows at once. Otherwise use
\cite[Definitions~2.1--2.3 and Theorem~3.34]{CVZ}. For any nonzero
complex tensor and singleton weights, the logarithm of the quantum
functional is at most the minimum, over choices of bases, of the
maximum weighted marginal entropy of a probability distribution
on the resulting support. We use only the bound in the displayed
coordinates of the square matrix $W$. Appendix~\ref{sec:cvz-proof}
proves this case together with all the preceding spectral properties. The support consists of $(j,j,i)$
with $W_{ij}\ne0$, so the two label marginals coincide. With natural logarithms there
is a probability matrix $P$ supported on the nonzero entries of
$W$, with column sums $v$ and row sums $w$, such that
\begin{equation}\label{eq:support}
 \ln Q_\theta(\colt(W))\le
 \alpha H(v)+\beta H(w),\qquad H(v)=-\sum_j v_j\ln v_j
\end{equation}
with zero terms omitted.

Give the labels masses $a_j=u_j^\beta$ and the rows masses
$b_i=u_i^{-\alpha}$ for $i\in B$, zero elsewhere. Each family
has sum $C$ by \eqref{eq:level}, since $r_t t^{-\alpha}=m_t t^\beta$
for $t>0$. Both masses are positive on the support of $P$, so
$C>0$. For every $P_{ij}>0$,
\[
 \alpha\ln a_j+\beta\ln b_i
 =\alpha\beta(\ln u_j-\ln u_i)\ge0 .
\]
The entropy bound $H(v)+\sum_j v_j\ln a_j\le\ln C$ follows by
summing $v_j\ln(a_j/(Cv_j))\le a_j/C-v_j$ on positive terms.
Apply the same bound to $w,b$. Taking their weighted sum and
averaging the last display under $P$ gives
$\alpha H(v)+\beta H(w)\le\ln C$. By \eqref{eq:coordinates} and
\eqref{eq:support} this proves $Q_\theta(\colt(Z))\le C$ and
completes the proof of Theorem~\ref{thm:minimum}.

For example, three copies of the first standard basis vector and
one of the second give $3^\alpha+1$ by direct sum. In general,
two lists with the same labelled bases have the same minimum,
even in different ambient dimensions.

\section{How many values determine the principal blocks?}\label{sec:recovery}

\subsection{The sample curve and its zeros}\label{sec:zeros}
Let $m_Z(t)$ count labels at level $t>0$, with zero for missing levels.
By \eqref{eq:minimum} and \eqref{eq:level}, the rank increment is
$m_Z(t)t$ and the sample curve has the expansion
\begin{equation}\label{eq:curve}
 G_Z(s)=\sum_{t>0}m_Z(t)t^s .
\end{equation}
This finite sum extends the curve continuously to all real $s$.
At $s=0$ it counts nonzero columns by Lemma~\ref{lem:triangular}.
At $s=1$ it gives the rank by saturation of the full list. Neither
endpoint requires a spectral minimum at a boundary weight.

Subtract two such curves and omit the zero coefficients to obtain
\begin{equation}\label{eq:diff}
 D(s)=\sum_{t\in S} c_t t^s,\qquad
 c_t=m_Z(t)-m_Y(t)\in\mathbb Z\setminus\{0\},
 \qquad c_t t\in\mathbb Z,\quad 0<t\le1 .
\end{equation}
Both one-sample arguments use the integrality of the differences
in rank increments $c_t t$.

\begin{lemma}[Zero count]\label{lem:zeros}
If $S$ is nonempty, $D$ has fewer than $|S|$ distinct real zeros.
Here the coefficients may be arbitrary nonzero real numbers.
\end{lemma}
\begin{proof}
This classical bound for exponentials is Theorem~1 of Tossavainen
\cite{Tossavainen} for at least two terms. A single term has no
zeros. For the induction step divide by $a^s$ for any $a\in S$
and differentiate. The term at $a$ disappears and the coefficient
of $(t/a)^s$ becomes $c_t(\ln t-\ln a)\ne0$ for each $t\ne a$.
Rolle's theorem gives a distinct derivative zero between consecutive
zeros. Multiplying the derivative by $a^s$ restores the original
bases of the remaining terms, so induction proves the assertion.
\end{proof}

Agreement at $|S|$ distinct positions forces equal data. Thus $2k$
positions suffice for two lists with at most $k$ positive blocks each.
Equal data give identical curves by \eqref{eq:curve}.

For $s=id$, $1\le i\le N$, $d>0$, $Nd<1$, Prony's method
\cite[Section~2]{PT} gives another proof. The equations are
$\sum_t c_t t^d(t^d)^j=0$ for $0\le j<N$. If the union of the
positive levels has size at most $N$, use Vandermonde inversion
at the distinct nonzero nodes $t^d$.

\subsection{Sharpness at prescribed rational positions}\label{sec:sharp}
To prove necessity we must produce two \emph{actual lists} with
different blocks. A real linear dependence at the selected positions
would leave the integrality conditions in \eqref{eq:diff} unresolved.

\begin{lemma}[Rational realization]\label{lem:blocks}
Given finitely many integer pairs $(m_i,r_i)$ with $1\le r_i\le m_i$,
there is a rational column list with $m_i$ labels at load $r_i/m_i$
for each $i$, adding multiplicities at coincident levels.
One may also append any number of zero columns.
\end{lemma}
\begin{proof}
For each $i$ take a uniform rational $r_i\times m_i$ matrix on a
separate row space. Such matrices follow from the elementary
specialization in Lemma~\ref{lem:specialize} with all $r_i$ rows
allowed at each label. This uses no planar input. In the direct sum
a basis selects exactly $r_i$ labels from block $i$, and all such
selections work. Indeed, restrictions of coordinate functionals
give the upper bounds $r_i$, and inverses of the selected minors
give the functionals for any full selection.

If two loads in a block differed, some active basis would contain
the higher label and omit the lower one. A swap gives another basis, so the mass
transfer in Lemma~\ref{lem:triangular} contradicts optimality. Hence all loads there coincide and
sum to $r_i$, as each active basis selects $r_i$ labels. A summand
with zero rows contributes only zero columns and selects no labels.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:recovery}(i)]
Fix fewer than $2k$ nonnegative rational positions and pad with
zeros to obtain $2k-1$ entries $s_j$. Take an integer $D_0\ge1$
with every $D_0s_j$ integral and form
\begin{equation}\label{eq:poly}
 P(X)=\prod_{j=1}^{2k-1}(1-2^{D_0s_j}X)
     =\sum_{i=0}^{2k-1}(-1)^i a_i X^i .
\end{equation}
Every $a_i$ is a positive integer. Multiplying by a new factor
$1-bX$ replaces $a_i$ by $a_i+b a_{i-1}$, with missing coefficients
read as zero. Put $N=D_0(2k-1)$ and set
\[
   t_i=2^{-D_0i},\qquad m_i=2^N a_i,\qquad r_i=2^{N-D_0i}a_i .
\]
All pairs satisfy Lemma~\ref{lem:blocks}. Assign the even $i$ to $Z$
and the odd $i$ to $Y$, as in Figure~\ref{fig:polynomial}.
The levels are distinct. Each list has exactly $k$
positive blocks and no zero columns, and only $Z$ has level one.
Yet
\[
  G_Z(s)-G_Y(s)=2^N P(2^{-D_0s})
\]
vanishes at every prescribed position.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
  box/.style={draw,rounded corners=1.3pt,inner sep=5pt,align=center}]
  \node[box] (p) at (0,0) {factor for each $s_j$\\$1-2^{D_0s_j}X$};
  \node[box] (a) at (5.15,0) {coefficient of $X^i$\\$(-1)^i a_i$};
  \node[box] (z) at (10.8,0.75) {$Z$ at $t_i$\\$2^N a_i$ labels};
  \node[box] (y) at (10.8,-0.75) {$Y$ at $t_i$\\$2^N a_i$ labels};
  \draw[->] (p)--node[above]{multiply}(a);
  \draw[->] (a.east)--node[above,sloped]{even $i$}(z.west);
  \draw[->] (a.east)--node[below,sloped]{odd $i$}(y.west);
\end{tikzpicture}
\caption{Turning prescribed zeros into two lists. The arrows split
the coefficients by sign and scale their magnitudes by $2^N$.
The same scale clears all rank denominators since $D_0 i\le N$.}
\label{fig:polynomial}
\end{figure}

\begin{corollary}[Endpoint information]\label{cor:endpoints}
Suppose each list has at most $k$ positive blocks.
Let $\mathcal E\subseteq\{0,1\}$ and $e=|\mathcal E|\le 2k$.
Given the values of $G_Z$ on $\mathcal E$, another $2k-e$ distinct
interior samples suffice. Any smaller set of fixed rational
interior positions can fail. For $k\ge2$,
$2k-3$ prescribed rational interior samples can fail even for
loopless lists of equal size and rank.
\end{corollary}
\begin{proof}
Count the known endpoints among the distinct positions for
sufficiency and insert them in \eqref{eq:poly} for necessity.
\end{proof}

\subsection{One rational position under a size bound}\label{sec:size}
Write $s=h/q$ in lowest terms with $0<h<q$.
The first obstruction at this position already occurs between
two single blocks. We show why additional blocks cannot lower
the critical size.

\begin{lemma}[Cancellation by rational ratios]\label{lem:trace}
Suppose $x_i>0$ and $x_i^q\in\Q$ for a common positive integer $q$.
In a finite relation $\sum_i c_i x_i=0$ with integer coefficients,
terms cancel separately within each class of rational ratios $x_i/x_j$.
\end{lemma}
\begin{proof}
The assertion also follows from the real-root independence theorem
of Carr and O'Sullivan \cite[Theorem~1.1]{CO} applied to one
representative per class. Distinct representatives cannot be rational
multiples. Here is a direct trace proof.

Divide the relation by a fixed $x_j$ and take the trace to $\Q$
from the field generated by the quotients. This field is finite
over $\Q$, since each quotient $y$ satisfies $y^q\in\Q$.
For $d=[\Q(y):\Q]$, the norm $v$ of $y$ from this simple
extension satisfies $v^q=(y^q)^d$. Hence $y^d=|v|\in\Q$ and the
minimal polynomial is $X^d-y^d$ by degree. If $y$ is irrational,
$d>1$ and the coefficient of $X^{d-1}$ is zero. Its trace vanishes
in the simple extension and hence also in the full field.
The rational quotients contribute their values times the field
degree, leaving exactly the relation in the class of $x_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}(ii)]
Let $M$ bound the number of columns in each list and suppose
$M<M_{h,q}$. In \eqref{eq:diff} we have $|c_t|\le M$. Write
$t=r/m$ with $m=|c_t|$ and $r=|c_t t|$, so $1\le r\le m\le M$.
If $S$ is nonempty and $D(h/q)=0$, apply Lemma~\ref{lem:trace}
to $x_t=t^{h/q}$, whose $q$th power is $t^h$. Each class must
contain at least two terms.

For two levels $t>u$ in the same class, $(t/u)^{h/q}$ and $t/u$
are rational. B\'ezout's identity for $h,q$ gives
$(t/u)^{1/q}=a/b$ with coprime integers $a>b\ge1$.
Writing $u=v/n$ as above gives
\[
   \frac{a^q}{b^q}=\frac{rn}{vm},\qquad
   a^q\le rn\le M^2<4^q,\qquad
   (a/b)^q=t/u\le M<2^q .
\]
The first inequality uses coprimality. Thus $a\le3$ and $a<2b$,
leaving only $a/b=3/2$. A class has at most two levels, since its
least level determines every larger one uniquely.

For the resulting cancelling pair we have
$n/m=(3/2)^h$ and $r/v=(3/2)^{q-h}$. Consequently
$m=2^h L$ and $n=3^h L$ for an integer $L\ge1$, and
$3^{q-h}\le r\le 2^h L$. This forces
\[
   M\ge n\ge 3^h\left\lceil\frac{3^{q-h}}{2^h}\right\rceil ,
\]
a contradiction.

For the reverse direction take either $(a,b)=(2,1)$ or $(3,2)$.
Put $L=\lceil a^{q-h}/b^h\rceil$. Use Lemma~\ref{lem:blocks}
with one block on each side, with respective size and rank
\begin{equation}\label{eq:pair}
    (b^h L,a^{q-h})\qquad\text{and}\qquad (a^h L,b^{q-h}).
\end{equation}
The choice of $L$ makes both ranks feasible. The levels have ratio
$(a/b)^q$, so their powers at $h/q$ exactly offset the inverse
size ratio. The two choices give larger sizes $2^q$ and
$3^h\lceil 3^{q-h}/2^h\rceil$, respectively. Choose the smaller
and, if desired, add zero columns to equalize the total sizes.
\end{proof}

At $s=1/3$, equivalently $\alpha=2/3$, the first collision occurs
at eight columns. Four independent columns and eight parallel
nonzero columns both give four at this position.

\subsection{One real position without a size bound}\label{sec:explicit}
\begin{proof}[Proof of Theorem~\ref{thm:recovery}(iii)]
There are only countably many possible nonempty differences
\eqref{eq:diff}, since their levels are rational and the
coefficients integral. By Lemma~\ref{lem:zeros} they exclude
only countably many positions altogether. Thus almost every
position works for all lists simultaneously.

To verify the specified position, set $q_0=4$,
$q_{j+1}=2^{2^{q_j}}$ and $s_*=\sum_{j\ge0}1/q_j$.
These powers of two satisfy $q_j\mid q_{j+1}$ and
$q_{j+1}\ge2q_j$, so $0<s_*<1$. Each partial sum through index $j$
has the form $s_j=p/q$, where $q=q_j$, $0\le p\le q$, and
\[
  0\le s_*-s_j\le 2/q_{j+1}.
\]
Suppose a nonempty difference $D$ vanishes at $s_*$.
By the mean value theorem,
\[
 |D(s_j)|\le A/q_{j+1},\qquad
 A=2\sum_{t\in S}|c_t\ln t| .
\]

The integrality in \eqref{eq:diff} removes the need for any common
denominator. Each summand $y_t=c_t t^{p/q}$ is an algebraic integer,
since
\[
 y_t^q=c_t^{q-p}(c_t t)^p\in\mathbb Z.
\]
The field generated by these summands has degree at most $q^{|S|}$,
by adjoining them one at a time. Every conjugate of $y_t$ has
absolute value $|y_t|\le |c_t|$. Set $C=1+\sum_t|c_t|$.
If $D(s_j)\ne0$, the absolute value of its field norm is at least
one. Keeping the original embedding and bounding all other factors
by $C$ gives
\begin{equation}\label{eq:norm}
  1\le |D(s_j)|C^{q^{|S|}-1}
    \le \frac{A C^{q^{|S|}-1}}{2^{2^q}} .
\end{equation}
Choose an integer $d$ with $2^d>\max(A,C)$. The numerator is at
most $2^{d q^{|S|}}$, and $d q^{|S|}<2^q$ for all sufficiently
large $q$. Hence every sufficiently late partial sum is a zero.
They are strictly increasing, contradicting Lemma~\ref{lem:zeros}.
The position $s_*$ is irrational by part~(i) with $k=1$.
\end{proof}

At a fixed rational position exact recovery therefore has a finite
size limit. The next section keeps the position $1/3$ and asks a
different question. Even when the whole local curve agrees, how
much can planar prices vary?

\section{A universal lower bound and the quantum price}\label{sec:benchmark}

For a uniform list, cyclic windows implement the covering argument
of Section~\ref{sec:cover} with $q=m$ and $a=r$, without rounding.
The local rules and multiplicativity alone give the lower bound
$\base$. The equal-weight quantum functional attains it.

\begin{theorem}\label{thm:benchmark}
If $f\in\mathcal L$ is multiplicative and $Z$ is a uniform complex
$r\times m$ matrix with $1\le r\le m$, then
\[
  \base\le h_f(Z)\le c\log_2 m .
\]
For any complex $r\times m$ matrix $B$ and any $g\in\mathcal L$
with $v_g(B)>0$,
\begin{equation}\label{eq:variation}
  h_g(B)-h_f(Z)\le L/2 .
\end{equation}
If $B$ is also uniform and $g$ is multiplicative, then
$|h_g(B)-h_f(Z)|\le L/2$.
\end{theorem}
\begin{proof}
At $\alpha=2/3$ Lemma~\ref{lem:copy} bounds the cost of
copying a common $q$-valued index by the factor $q^{1/3}$.
We use a direct cyclic construction to identify the benchmark
without invoking the quantum functional.

For this construction, index both wire labels and columns from
zero, taking column indices modulo $m$. Tensor the wire $E_{[r]}$
with $\colt(Z)$. On each label leg send $(i,k)$ to $(i,j)$ with
$j=k-i\bmod m$. The inverse $(i,j)\mapsto(i,i+j\bmod m)$ gives
\[
 X=\sum_{i=0}^{r-1}\sum_{j=0}^{m-1}
     e_{(i,j)}\otimes e_{(i,j)}\otimes z_{i+j\bmod m},\qquad f(X)=r^{2/3}f(\colt(Z)).
\]
Here $j$ is the start of a cyclic window and $i$ the position in it.
Both legs separately record $j$, so copying it costs a factor of at most
$m^{1/3}$. The term with label $(i,j)$ now has third factor
$z_{i+j}\otimes e_j$ with $i+j$ taken modulo $m$.
Since $r\le m$, the $r$ indices at each $j$ are distinct and the
corresponding columns form a basis by uniformity. In block $j$ we
can now send $z_{i+j}$ to $e_i$ for all $i$ at once. The inverses
of these bases give a single block diagonal map on the third factor.
The output is the three-way diagonal of order $rm$.
Thus
\begin{equation}\label{eq:cyclic}
 rm\le r^{2/3} f(\colt(Z))\, m^{1/3}.
\end{equation}
Taking logarithms gives the lower bound. Lemma~\ref{lem:diagonal}
gives the upper bound even for $g$ and $B$ as in \eqref{eq:variation}.
Subtracting $\base$ gives $L/2$. Interchanging the two inputs and
evaluations when both lower bounds apply gives the absolute bound.
\end{proof}

\begin{corollary}\label{cor:quantum}
The equal-weight quantum functional $Q$ is a multiplicative member
of $\mathcal L$ and gives $h_Q(Z)=\base$ on every uniform complex
$r\times m$ matrix.
\end{corollary}
\begin{proof}
Section~\ref{sec:entropy} gives membership. For equal weights the
marginal entropy bounds give $Q(X)\le(d_1d_2d_3)^{1/3}$.
At dimensions $m,m,r$ it gives $h_Q(Z)\le\base$, so
Theorem~\ref{thm:benchmark} forces equality.
\end{proof}

\section{A sparse starting realization}\label{sec:low}
\begin{theorem}[A common low-price realization]\label{thm:low}
There are sets $\Gamma_j\subseteq [R]$ of size at most $d$ with the following
property. Prescribe an infinite subset of $\Q$ independently for each
entry of $P\in\Q^{r\times R}$ and each position $(i,j)$ with $i\in \Gamma_j$
in $S\in\Q^{R\times m}$. One can choose all these entries in their
prescribed sets and put zeros elsewhere in $S$ so that $A=PS$ is
uniform. For the same pair $P,S$, every $f\in\mathcal L$ has $\val(A)>0$ and
\[
   \bits(A)\le\ceiling .
\]
\end{theorem}

The separate sets permit arithmetic restrictions on individual entries.
For example, excluding zero from the allowed entries of $S$ makes
its column supports exactly $\Gamma_j$.

Figure~\ref{fig:roles} shows why we factor $A$. A matching certifies
each minor separately. The price bound uses all the rows of $S$ and
places the columns of $P$ in the third tensor factor.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
  box/.style={draw,rounded corners=1.3pt,inner sep=5pt,align=center}]
  \node[box] (x) at (0,0.05) {column $e(a)$};
  \node[box] (y) at (5.7,0.05) {row $\sigma(a)$};
  \node[box] (z) at (11.4,0.05) {output $a$};
  \draw[->] (x)--node[above] {matching in $S$} (y);
  \draw[->] (y)--node[above] {row selection in $P$} (z);
  \node[box] (a) at (0,-1.55) {labels in $I_i$};
  \node[box] (b) at (5.7,-1.55) {row tensor $X_i$};
  \node[box] (c) at (11.4,-1.55) {$\colt(PS)$};
  \draw[->] (a)--node[above] {local maps} (b);
  \draw[->] (b)--node[above] {sum over $i$} (c);
\end{tikzpicture}
\caption{Two uses of $S$. Above, the arrows give a specialization for
one minor. Setting the matched entries in $S$ and $P$ to one
and all others to zero makes $(PS)_e=I_r$. Below, $I_i=\{j:S_{ij}\ne0\}$ for the final matrix and the
last arrow is ordinary addition of tensors in a common space.}
\label{fig:roles}
\end{figure}

\subsection{Finding the support}\label{sec:support}

We need every collection of at most $r$ columns to have enough
candidate rows. For a family $(\Gamma_j)_{j\in[m]}$ set
$\Gamma(J)=\bigcup_{j\in J}\Gamma_j$. The desired property is
\begin{equation}\label{eq:hall}
    |\Gamma(J)|\ge |J|\quad\text{whenever }|J|\le r.
\end{equation}
The argument is the elementary random bipartite expansion method.
For a fixed ratio of the two vertex classes see, for example,
Hopkins and Lovett \cite[Claims~3.7--3.8]{HL}. We give the count
with the two sizes independent.

\begin{lemma}\label{lem:draws}
Let $p\ge0$ be an integer, $8r\le R$, and $16m\le R\,8^p$.
Then there exist sets $\Gamma_j\subseteq[R]$ satisfying \eqref{eq:hall} with
$|\Gamma_j|\le p+2$.
\end{lemma}
\begin{proof}
Write $d=p+2$ for this proof. For each column draw $d$ row indices
with replacement, with all $md$ draws independent and uniform. Let
$\Gamma_j$ be the set of indices drawn for column $j$.

Fix $i$ with $1\le i\le r$. For particular sets $J,K$ of $i$ columns
and $i$ rows, respectively, the fraction of outcomes with
$\Gamma(J)\subseteq K$ is
\begin{equation}\label{eq:trap}
  \frac{i^{di}R^{d(m-i)}}{R^{dm}}
    =\left(\frac{i}{R}\right)^{di}.
\end{equation}
Indeed $di$ specified draws have $i$ choices apiece, and every other
draw is unrestricted. If $|\Gamma(J)|\le i$, we can enlarge $\Gamma(J)$ to
such a $K$ since $i\le r\le R$. Avoiding all these events therefore
gives the strict inequality $|\Gamma(J)|>i$ for $1\le i\le r$.

The fraction covered for this $i$ is bounded by
\begin{align}
  \binom mi\binom Ri (i/R)^{di}
  &\le \left[\left(\frac{\e m}{i}\right)
             \left(\frac{\e R}{i}\right)
             \left(\frac{i}{R}\right)^{p+2}\right]^i \notag\\
  &= \left[\e^2\frac{m}{R}\left(\frac{i}{R}\right)^p\right]^i
   \le 2^{-i}. \label{eq:one-size}
\end{align}
Here we used the binomial bound $\binom ni\le(\e n/i)^i$,
$\e^2\le8$, $i/R\le 1/8$ and $m/(R\,8^p)\le 1/16$.
Summing over $i$ covers at most $1-2^{-r}<1$ of the sample space.
Choose an uncovered outcome. Repetitions can only reduce the size
of a column's candidate set.
\end{proof}

For the sizes in \eqref{eq:params}, put $p=\lceil(L+4)/3\rceil-1$.
Since $L\ge0$, we have $p\ge1$ and $d=p+2$. Now $L+1\le3p$
gives $2m/r\le8^p$. Thus $16m\le8r\,8^p$ and
Lemma~\ref{lem:draws} supplies the desired support.

\subsection{Realizing all the minors}\label{sec:realization}

We now convert the support into numerical matrices. The use of
independent indeterminates in an incidence matrix is classical in
the representation of transversal matroids. See Rutherford and Whitty
\cite[Theorems~2 and~3]{RW} for accounts of the results of
Mirsky--Perfect and Piff--Welsh. We need to include the entries of the
left factor at the same time and to respect separate restrictions on
each variable.

\begin{lemma}\label{lem:specialize}
Allow any auxiliary dimension $R$. Let $\Gamma_j\subseteq[R]$ satisfy
\eqref{eq:hall}. For any choice of the
infinite sets in Theorem~\ref{thm:low}, there exist $P,S$ respecting
the prescribed entries and support for which $PS$ is uniform.
\end{lemma}
\begin{proof}
Give every entry of $P$ and every allowed entry of $S$ its own
indeterminate. For each injection $e:[r]\hookrightarrow[m]$ form
the polynomial
\[
    q_e=\det (PS)_e .
\]
To show $q_e\ne0$, consider the $r$ sets $\Gamma_{e(a)}$.
For any subset of their indices, \eqref{eq:hall} bounds the size of
the union below by the number of chosen indices. Hall's theorem
\cite{Hall} therefore supplies an injection $\sigma:[r]\hookrightarrow[R]$
with $\sigma(a)\in \Gamma_{e(a)}$ for each $a$.

Set $S_{\sigma(a),e(a)}=1$ and $P_{a,\sigma(a)}=1$ for every $a$.
Set every remaining variable to zero. Then row $a$ of $P$ picks row
$\sigma(a)$ of $S$, so $(PS)_e$ becomes the identity. This assignment
only tests whether the polynomial vanishes identically. It can depend
on $e$ and need not lie in the prescribed sets.

The product of the finitely many $q_e$ is a nonzero polynomial over
$\Q$. By the polynomial identity principle on a product of infinite
sets, it cannot vanish throughout the box of allowed values.
Choose a point of the box where the product is nonzero. This single
assignment works for every $e$.
\end{proof}

\subsection{The price of a sparse factorization}\label{sec:bound}

\begin{proposition}\label{prop:row}
Let $P,S$ be rational matrices of sizes $r\times R$ and $R\times m$,
respectively, with at most $d$ nonzeros in each column of $S$.
For $f\in\mathcal L$ put $I_i=\{j:S_{ij}\ne0\}$ and $d_i=|I_i|$. Then
\begin{equation}\label{eq:holder}
   \val(PS)\le\sum_{i=1}^R d_i^{2/3}
        \le R^{1/3}(md)^{2/3}.
\end{equation}
\end{proposition}
\begin{proof}
We use the row decomposition from the proof of
\cite[Lemma~3.2, pp.~12--13]{FFT}. Here it works for any left
factor $P$ using only the three local rules.
Let $p_i$ be column $i$ of $P$. The tensor
\[
    X_i=\sum_{j\in I_i} S_{ij}\,e_j\otimes e_j\otimes p_i
\]
is a local image of $E_{I_i}$. Send its first copy of $e_j$ to
$S_{ij}e_j$, its second to $e_j$, and its third factor's generator to
$p_i$, in the ambient spaces $\C^m,\C^m,\C^r$ respectively. Thus $f(X_i)\le d_i^{2/3}$. Matrix multiplication gives
$\colt(PS)=\sum_i X_i$ in a common space, so Lemma~\ref{lem:operations}
yields the first inequality.
Counting nonzeros by columns gives $\sum_i d_i\le md$. Applying
H\"older's inequality to $1$ and $d_i^{2/3}$ with exponents $3$ and
$3/2$ proves the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:low}]
Choose the sets as in Section~\ref{sec:support}, then use
Lemma~\ref{lem:specialize}. Since $1\le r\le m$, uniformity forces
$\colt(A)\ne0$, so $\val(A)\ge1$. Substitute $R=8r$ in
\eqref{eq:holder} and take $c$ times the binary logarithm. This gives
\[
   \bits(A)\le\tfrac12\log_2(8r)+\log_2(md)=\ceiling .
\]
None of the choices of the support or its entries used $f$.
\end{proof}

\section{A common interval and a price test}\label{sec:pencil}
\label{sec:transfer}
Take $A$ from Theorem~\ref{thm:low} and put $J(g)=c\log_2(2^{g/c}-1)$
for $g>0$.
\begin{theorem}[Transfer from a direction]\label{thm:transfer}
For each rational $V$ of the same size, each seminorm $N$ and each
$\varepsilon>0$, there is a $\delta\in(0,\varepsilon]$ such that
$[0,\delta)$ gives sign and displacement control as in
Theorem~\ref{thm:main}. For any $f\in\mathcal L$, $g>0$ and
$\lambda\in\C^\times$ put $B=A+\lambda V$. Then
\begin{equation}\label{eq:jump}
  \val(V)>0,\quad\bits(V)\ge\ceiling+g
  \quad\Longrightarrow\quad
  \val(B)>0,\quad\bits(B)\ge \ceiling+J(g).
\end{equation}
We have $J(g)>0$ exactly for $g>c$, and $J(g)\ge g-c$ for $g\ge c$.
\end{theorem}

Figure~\ref{fig:interval} illustrates the roles of the real and rational
parameters. The common upper bound $\ceiling$ in \eqref{eq:jump}
will let us compare different evaluations at $A$ and $B$.

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
The sign argument only requires uniformity of $A$.
First work over $\R$. For each $e$ the function
$u\mapsto \det A_e\det(A+uV)_e$ is continuous and positive at zero.
Intersecting its positivity neighborhoods over all injections gives
an interval $|u|<\eta$ on which \eqref{eq:sign} holds.
For $u\ge0$ the displacement has size $uN(V)$. Shrink the interval
to $0\le u<\delta$ so that $\delta\le\varepsilon$ and
$uN(V)<\varepsilon$ there. This uses only positive homogeneity along
the particular ray. The interval contains positive rationals by density.
The signs certify uniformity at the rational endpoint, hence also over
$\C$ by Section~\ref{sec:setup}.

Now take any nonzero complex $\lambda$ and set $B=A+\lambda V$. By
\eqref{eq:tensor}, $\colt(B)=\colt(A)+\lambda\colt(V)$. Apply the first
two rules through Lemma~\ref{lem:operations}, once to this expression
and once to $\lambda\colt(V)=\colt(B)-\colt(A)$. We obtain
\begin{equation}\label{eq:two-sides}
  \val(V)-\val(A)\le\val(B)\le\val(V)+\val(A).
\end{equation}
No smallness condition on $\lambda$ occurs in this step.

Set $u_0=2^{\ceiling/c}$. Under the hypotheses of \eqref{eq:jump},
we have $0<\val(A)\le u_0$ and
\[
    \frac{\val(B)}{u_0}
       \ge \frac{\val(V)}{u_0}-1
       \ge 2^{g/c}-1>0 .
\]
Taking logarithms yields \eqref{eq:jump}.
In fact, the price estimate only needs the first two rules and
works for arbitrary complex $A,V$ with positive values. One may
replace $\ceiling$ throughout by any upper bound for $\bits(A)$,
including $\bits(A)$ itself. Finally $J(g)>0$
exactly when $2^{g/c}>2$, and for $g\ge c$ we have
$2^{g/c}-1\ge 2^{g/c}/2$, giving $J(g)\ge g-c$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
  \draw[thin] (-0.45,0)--(0,0);
  \draw[thin,->] (11,0)--(12.2,0) node[right] {$u$};
  \draw[line width=1.3pt] (0,0)--(7.6,0);
  \draw[dashed] (7.6,0)--(11,0);
  \draw[fill=black] (0,0) circle (2pt) node[below=3pt] {$0$};
  \draw[fill=black] (7.6,0) circle (2pt) node[below=3pt] {$\lambda\in\Q$};
  \draw[fill=white] (11,0) circle (2.5pt) node[below=3pt] {$\delta$};
  \node[above=3pt] at (0,0) {$A$};
  \node[above=3pt] at (7.6,0) {$B=A+\lambda V$};
  \draw[<->] (0,-0.86)--node[fill=white,inner sep=2pt] {$0\le u\le \lambda$ preserves all signs} (7.6,-0.86);
\end{tikzpicture}
\caption{The heavy segment $[0,\lambda]$ lies in $[0,\delta)$, where
all signs persist and the displacement is less than $\varepsilon$.
The rational endpoint keeps $B$ rational. The price test works at every
nonzero complex parameter.}
\label{fig:interval}
\end{figure}

\section{A high price from two bases}\label{sec:walsh}

We adapt the Gram comparison in the proof of
\cite[Lemma~3.1, pp.~11--12]{FFT} to a fixed unit equilateral triangle.
Pairing two copies of the list exposes two Walsh tables in the
off-diagonal blocks. We estimate their price on a rectangle and
use only an upper bound on the reflected triangle. This leaves a
lower bound on the prescribed triangle for every $H\in\mathcal H$.

Tomar \cite[Lemma~5.3]{Tomar} treats Kronecker products of
matrices $\bigl(\begin{smallmatrix}1&1\\1&\phi\end{smallmatrix}\bigr)$
with $\phi\notin\{0,1\}$.
For a related contraction on reflected triangles in a stabilizer
rank argument, see Liu and Zhou \cite[proof of Theorem~1, p.~5]{LZ}.

\subsection{A bilinear pairing}\label{sec:pairing}
Let $k\ge0$ be an integer, $G=\mathbb F_2^k$ and $n=|G|=2^k$.
Over a field $K$ of characteristic zero put
\[
   W_{xy}=(-1)^{\sum_i x_i y_i},\qquad U=[\,I_n\ \ W\,],\qquad x,y\in G ,
\]
where the exponent is computed in $\mathbb F_2$.
The rows of $U$ are indexed by $G$ and the columns by $G\sqcup G$. The matrix $U$ is
obtained by extending scalars from $\Q$. For matrices $M$ with row
and column indices in the same set define
\[
   C_M(x,x',y,y')=\mathbf 1_{x=x'}\mathbf 1_{y=y'}M_{xy}.
\]
As in \eqref{eq:tensor}, write $\colt(V)_{xx'z}=\mathbf 1_{x=x'}V_{zx}$
for arbitrary finite index sets. Contracting at the last factor uses the
bilinear pairing
\begin{equation}\label{eq:contraction}
 \sum_z \colt(U)_{xx'z}\colt(V)_{yy'z}
       = C_{U^{\top}V}(x,x',y,y').
\end{equation}
Matrix multiplication gives this identity whenever $U,V$ share
their row and column index sets.

\begin{proposition}\label{prop:gram}
The matrix $W$ is symmetric, with $W^{-1}=W/n$, and
\[
   U^{\top} U=
      \begin{pmatrix} I_n&W\\ W&nI_n\end{pmatrix}.
\]
Let $D=\operatorname{diag}(I_n,nI_n)$, and let $\tau$ swap the two
copies of $G$ in the column index set of $U$. Then
\begin{equation}\label{eq:gram}
 C_{U^{\top} U}(x,x',y,y') =
 C_D(x,x',y,y')+(C_W\oplus C_W)(x,x',\tau y,\tau y').
\end{equation}
The addition on the right is ordinary tensor addition. The direct sum
inside the second term separates the copies in all four factors.
\end{proposition}
\begin{proof}
Symmetry follows from the dot product, and
$W_{x+y,z}=W_{xz}W_{yz}$. For $x\ne0$ choose a coordinate with $x_i=1$.
Translating the summation variable by its unit vector permutes $G$ and
negates the summands. Hence
\begin{equation}\label{eq:character}
    \sum_{y\in G} W_{xy}=n\mathbf 1_{x=0}.
\end{equation}
For $x=0$ every term is one. The $(x,z)$ entry of $W^2$ is the
character sum for $x+z$, which gives $W^2=nI_n$ and the inverse.
Block multiplication gives the Gram matrix. Its two off-diagonal blocks
become diagonal blocks after interchanging the copies of $G$ for both
$y$ and $y'$. Evaluating on the two blocks of each index proves
\eqref{eq:gram}.
\end{proof}

\subsection{The four indices of the character table}\label{sec:cuts}

In the rectangle method the relevant indices are the two copies of
the row label and the two copies of the column label. Two descriptions
are useful. A change of basis exhibits a subgroup, while the original
coordinates give the ranks directly. The calculations below are
independent of the existence of a compatible system of planar prices.

\begin{proposition}\label{prop:cuts}
Applying $W$ to the last two legs of $C_W$ gives $n$ times the indicator
of the additive subgroup
\[
    \{(x,x,z,x+z): x,z\in G\}\subseteq G^4.
\]
The ranks of the flattenings of $C_W$ are as follows.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Partition of the indices $(x,x',y,y')$ & Rank\\
\midrule
Any one index against the other three & $n$\\
$(x,x')$ against $(y,y')$ & $n$\\
$(x,y)$ against $(x',y')$ or $(x,y')$ against $(x',y)$ & $n^2$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
The equations $x=x'$ and $x+z=w$ are closed under addition and
negation and contain the zero tuple. At $(x,x',z,w)$ the transformed
coefficient is
\begin{align*}
 \sum_{y,y'}W_{zy} W_{wy'} C_W(x,x',y,y')
   &=\mathbf 1_{x=x'}\sum_y W_{x+z+w,y}\\
   &=n\mathbf 1_{x=x'}\mathbf 1_{x+z=w},
\end{align*}
by \eqref{eq:character}.

Isolating $x$ gives a matrix with $n$ rows. Since $W_{x,0}=1$, its columns
$(x',0,0)$ form the identity. The tensor is unchanged by exchanging either pair
of copies or by interchanging the row and column pairs. This accounts
for all singletons. For $(x,x')$ against $(y,y')$, only equal pairs
can contribute, and the corresponding submatrix is $W$. The matrix
factors through the $n$ row labels by inserting zero rows and columns
around $W$, so its rank is exactly $n$. For $(x,y)$ against $(x',y')$
the matrix is diagonal with nonzero entries $W_{xy}$. Exchanging
$y,y'$ gives the remaining case.
\end{proof}

\subsection{Two triangles and their rectangle}\label{sec:rectangle}

Fix $H\in\mathcal H$ and choose coordinates in which the column leg
of our triangle lies at the origin $O$ and its label legs at
$(-\sqrt3/2,\pm1/2)$. Add their reflections $(\sqrt3/2,\pm1/2)$.
The rectangle has vertical sides of length $1$, horizontal sides
of length $\sqrt3$ and diagonals of length $2$ meeting at $O$.
Write $f,g$ for the normalized evaluations on the left and right
triangles, respectively. Each is in $\mathcal L$. We do not assume
that a reflection preserves prices.
Both the rectangle and its union with $O$ have semiperimeter
$\Delta=1+\sqrt3$. For a nonzero tensor $X$ on the four corners,
write $H(X)$ for its price in bits and $\Phi(X)=2^{H(X)/\Delta}$
for its normalized value. Put $\Phi(0)=0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\z in {0/A,7.3/B}{
  \begin{scope}[shift={(\x,0)}]
    \coordinate (\z a) at (-2.078,-1.2);
    \coordinate (\z b) at (-2.078,1.2);
    \coordinate (\z c) at (2.078,-1.2);
    \coordinate (\z d) at (2.078,1.2);
  \end{scope}
}
\draw[thin,densely dashed] (Aa)--(Ac) (Ab)--(Ad);
\draw[thick] (Aa)--(Ab)--(0,0)--cycle (Ac)--(Ad)--(0,0)--cycle;
\node at (-1.43,0) {$f$};
\node at (1.43,0) {$g$};
\fill (0,0) circle (2pt) node[above=4pt] {$O$};
\draw[->,thick,>=Stealth] (2.75,0)--(4.55,0) node[midway,above] {pair at $O$};
\draw[thick] (Ba)--(Bb) (Bc)--(Bd) (Ba)--(Bd) (Bb)--(Bc);
\draw[thin,densely dashed] (Ba)--(Bc) (Bb)--(Bd);
\foreach \z in {A,B}{
  \foreach \pt/\pos/\lab in {a/left/x',b/left/x,c/right/y',d/right/y}{
    \fill (\z\pt) circle(1.7pt) node[\pos] {$\lab$};
  }
}
\node at (0,-1.67) {two triangles of semiperimeter $c$};
\node at (7.3,-1.67) {rectangle of semiperimeter $\Delta$};
\end{tikzpicture}
\caption{The arrow contracts the two column legs at $O$.
Number the corners $1,2,3,4$ in the order $x,x',y,y'$.
On the right, $12,34$ have length $1$ and $14,23$ have length $2$.
These four solid segments each have weight $k/2$ in
\eqref{eq:cut-cost}. Their crossing carries no tensor leg.}
\label{fig:plane}
\end{figure}

Figure~\ref{fig:plane} shows the pairing. Take complex matrices $M,N$
with the same row and column index sets and with $v_f(M),v_g(N)>0$.

Group the two column legs at $O$. The product of the two lists
has bit price $h_f(M)+h_g(N)$. At $O$ contract the column indices
by the linear map $e_i\otimes e_j\mapsto\mathbf 1_{i=j}$.
Deleting the trivial central leg and using \eqref{eq:contraction}
gives
\begin{equation}\label{eq:pairing-bound}
  \Phi(C_{M^{\top}N})\le 2^{(h_f(M)+h_g(N))/\Delta}.
\end{equation}

\begin{lemma}[Character table on the rectangle]\label{lem:cut-price}
For every $H\in\mathcal H$,
\begin{equation}\label{eq:character-price}
  \Phi(C_W)=2^{3k/\Delta}.
\end{equation}
\end{lemma}
\begin{proof}
The rectangle value appears in \cite[Theorem~2.2]{FFT}.
We use the weighted swap of \cite[Section~2.3]{FFT}. Two long diameters let us work directly with the price at each
placement. Write $w(A,B,C)$ for half the sum of the three distances,
$AB$ for the distance from $A$ to $B$, and $V(X)=2^{H(X)}$ for the
unnormalized value of a nonzero tensor. Set $V(0)=0$.

First, suppose that the coordinates at $A,B$ separately determine
a common label with $n$ possibilities on the support of $X$. Adjoining
a copy at $C$ costs at most a factor
\begin{equation}\label{eq:placed-copy}
  n^{w(A,B,C)-AB}
\end{equation}
in $V$, with all other legs left in place. To see this, apply the
interpolation in Lemma~\ref{lem:slices} at the three indicated sites.
A sum of $M$ products of local maps there can be implemented by a
shared $M$-label on $A,B,C$. Each map uses the label to select its
matrix, then the label is summed out. The resulting factor in $V$ is
$M^{w(A,B,C)}$. The power argument for a minimal slice therefore
still applies, since $(mR+1)^{w(A,B,C)/m}$ tends to one. The two slices
in Lemma~\ref{lem:copy} now give the copied tensor together with
a free $n$-wire on $A,B$, at cost $(4n)^{w(A,B,C)}$. Using a single
$n^m$-label for $m$ copies removes the factor $4^{w(A,B,C)}$
after taking $m$th roots. Dividing by the wire value proves
\eqref{eq:placed-copy}.

Write $F(A,B;C,D)$ for $V(C_W)$ with the first repeated index at
$A,B$ and the second at $C,D$. Copying the first index to $P$ and
contracting its old copy at $A$ gives
\[
 F(P,B;C,D)\le F(A,B;C,D)n^{w(A,B,P)-AB}.
\]
We may move the other index in the same way. Starting from two
independent wires, copy both indices to $Z$ and contract against $W$.
This gives
\[
 F(A,B;C,D)\le n^{w(A,B,Z)+w(C,D,Z)}.
\]
If $Z$ lies on both segments, the copies are free. Starting instead
from $C_W$ and contracting the copies against the entrywise reciprocals
of $W$ recovers the independent wires. Hence in this case
$F(A,B;C,D)=n^{AB+CD}$. For our rectangle, copying to the center
immediately gives the upper bound $n^3$.

For the reverse inequality we use the local restriction
\begin{equation}\label{eq:swap}
 F(P,V;R,U)\le F(P,A;R,B)F(A,U;B,V).
\end{equation}
In the site lists $V$ denotes a point. The input phases have
coefficients $W_{ij}$ and $W_{\ell m}$ on their repeated indices.
At $A,B$ pair the two incoming legs against $W$. Apply the Walsh
matrix at the remaining four sites $P,R,U,V$, with respective output
labels $x,y,u,v$. Including one scalar factor, the result is
\[
 n^{-3}\!\sum_{i,j,\ell,m}
 W_{xi}W_{yj}W_{i\ell}W_{jm}W_{u\ell}W_{vm}W_{ij}W_{\ell m}
 =\mathbf 1_{x=v}\mathbf 1_{y=u}W_{xy}.
\]
Indeed the $m$-sum forces $\ell=j+v$ and supplies a factor $n$.
The remaining character in $i,j$ is
$W_{x+v,i}W_{y+u,j}W_{uv}$, proving \eqref{eq:swap} by orthogonality.

Translate the coordinate system so that $O=(0,1)$. Let $s=\sqrt3$.
Write $r_\pm(t)=(\pm st/2,t/2)$, $A=r_-(1)$, $B=r_+(1)$, and
$A' = (-s/2,3/2)$, $B'=(s/2,3/2)$. For $T\ge2$ choose
\[
 P=r_-(T),\quad R=r_+(T),\quad U=r_+(-T),\quad V=r_-(-T).
\]
Figure~\ref{fig:rays} shows both factors and the effect of the swap.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.85cm,font=\small,>=Stealth]
\foreach \n in {0,1,2}{
  \begin{scope}[shift={(6.65*\n,0)}]
    \coordinate (P\n) at (-2.598,1.5);
    \coordinate (R\n) at (2.598,1.5);
    \coordinate (A\n) at (-.866,.5);
    \coordinate (B\n) at (.866,.5);
    \coordinate (U\n) at (-2.598,-1.5);
    \coordinate (V\n) at (2.598,-1.5);
    \coordinate (Z\n) at (0,0);
  \end{scope}
}
\coordinate (S) at (-.866,1.5);
\coordinate (T) at (.866,1.5);
\draw[thin,dashed] (A0)--(S) (B0)--(T);
\draw[->,thin] (S)--(P0);
\draw[->,thin] (T)--(R0);
\draw[thick] (P0)--(A0) (R0)--(B0);
\draw[thick] (A1)--(U1) (B1)--(V1);
\draw[densely dashed] (A1)--(Z1)--(B1) (U1)--(Z1)--(V1);
\draw[thick] (P2)--(V2) (R2)--(U2);
\foreach \n in {0,2}{
 \fill (P\n) circle (1.6pt) node[above] {$P$};
 \fill (R\n) circle (1.6pt) node[above] {$R$};}
\foreach \n in {1,2}{
 \fill (U\n) circle (1.6pt) node[below] {$U$};
 \fill (V\n) circle (1.6pt) node[below] {$V$};
 \fill (Z\n) circle(1.6pt) node[below=3pt] {$Z$};}
\foreach \n in {0,1}{
 \fill (A\n) circle (1.6pt);
 \fill (B\n) circle (1.6pt);}
\node[below] at (A0) {$A$};
\node[below] at (B0) {$B$};
\node[above] at (A1) {$A$};
\node[above] at (B1) {$B$};
\draw[fill=white] (S) circle (1.8pt) node[above] {$A'$};
\draw[fill=white] (T) circle (1.8pt) node[above] {$B'$};
\node at (0,-2.5) {$F(P,A;R,B)$};
\node at (6.65,-2.5) {$F(A,U;B,V)$};
\node at (13.3,-2.5) {$F(P,V;R,U)$};
\node at (3.32,0) {$\times$};
\node at (9.97,0) {$\ge$};
\end{tikzpicture}
\caption{The swap for $T=3$. The new diameters meet at $Z=(0,0)$,
below the rectangle center $O=(0,1)$. Solid segments join copies
of each label. The arrows on the left move the upper vertices outward.
The dashed lines in the middle show both labels copied to $Z$.
On the right both segments contain $Z$, so the phase costs
exactly the sum of their lengths times $\log_2 n$ in bits.}
\label{fig:rays}
\end{figure}

The output segments $PV$ and $RU$ in the right panel of
Figure~\ref{fig:rays} meet at $Z$. Thus the left side of
\eqref{eq:swap} is $n^{4T}$. Put
\[
 d_T=\sqrt{(T-3/2)^2+3/4},\qquad e_T=\sqrt{(T-1/2)^2+3/4}.
\]
Moving $A',B'$ to $P,R$ costs at most $n^{d_T+T-2}$, since
$A'P=B'R=d_T$ and $AP=BR=T-1$. Copying to $(0,0)$ bounds the
second factor in \eqref{eq:swap} by $n^{e_T+T+1}$ since
$AU=BV=e_T$. We obtain
\[
 n^{4T}\le F(A',A;B',B)n^{d_T+e_T+2T-1}.
\]
Given $\varepsilon>0$, take $T=2+1/\varepsilon$.
For $t\ge T-2$, squaring gives $\sqrt{t^2+3/4}\le t+\varepsilon/2$,
so $d_T+e_T\le 2T-2+\varepsilon$. Thus
$F(A',A;B',B)\ge n^{3-\varepsilon}$ for every $\varepsilon>0$.
Taking the limit and raising the resulting value $n^3$ to the power
$1/\Delta$ proves the formula.
\end{proof}

\paragraph{The cut formula for this code.}
The Gaussian formula of \cite[Theorem~A.1]{ATG} computes prices
of abelian codes from half-space cuts. For the code here we can now
deduce its calibrated form directly. Proposition~\ref{prop:cuts}
transforms $C_W$ by invertible local maps and a nonzero rescaling
to an indicator $X$ of an additive subgroup of $G^4$.
Both tensors have the same price.

We first compute the cut ranks of $X$ in
these transformed coordinates. Its
entries at $(a,b,c',d')$ are $\mathbf 1_{a=b}\mathbf 1_{a+c'=d'}$.
Every singleton flattening contains an identity matrix of order $n$.
For either of the first two indices, fix the other three at
$(s,0,s)$ in their listed order as $s$ varies. For either of the
last two, use $(0,0,s)$. The cut separating the vertical sides has
only $n$ potentially nonzero rows, and rows $(s,s)$ against
columns $(0,u)$ give the identity. Separating the lower from the
upper endpoints gives rank $n^2$, since row $(s,u)$ has its unique
one in column $(s,s+u)$, with distinct columns for distinct rows.

A line gives four bits, one for each corner in the open half-plane
above a projection threshold. Let $M$ be any linear functional
on functions of these bits that depends only on realizable patterns
and takes the four wire crossing indicators $12,34,14,23$ to their
lengths $1,1,2,2$. The Gaussian integral in
\cite[Theorem~A.1 and the two-point case following it]{ATG}
is one motivation for these conditions. A finite choice gives
weight $(\sqrt3-1)/2$ to each singleton, $2-\sqrt3$ to
$\{1,3\}$ and one to $\{1,2\}$, with zero weight elsewhere.
These six patterns all occur. Indeed, the projections at the
corners may be any $x,y,z,w$ with $x+w=y+z$ up to a common shift.
Take the projection vector $((z-x)/\sqrt3,x-y)$ in the centered
coordinates. Its four projections are the prescribed numbers
minus $(x+w)/2$, so shifting the threshold gives the same bits.

Let $\chi_{ij}$ be one when corners $i,j$ lie on different sides
of the threshold and zero otherwise. On every such cut the log rank is
\begin{equation}\label{eq:cut-cost}
  \frac{k}{2}(\chi_{12}+\chi_{34}+\chi_{14}+\chi_{23}),
\end{equation}
with the corners numbered in the order $x,x',y,y'$ of
Figure~\ref{fig:plane}. A singleton and a split between vertical
sides each cut two of the indicated segments. A split between levels
cuts all four. A cut separating the two diagonals cannot arise,
since both opposite pairs have the same projection sum. If one
pair lay strictly above the threshold and the other at or below it,
these sums would be strictly ordered.
The trivial cuts give zero. Applying $M$ to \eqref{eq:cut-cost}
gives $k(1+1+2+2)/2=3k$. This equals $H(X)$ by
Lemma~\ref{lem:cut-price}, proving the calibrated cut formula for
every code in this sequence with a common choice of $M$.

\begin{theorem}[Two-basis excess]\label{thm:rectangle}
Let $k\ge1$ and $H\in\mathcal H$. Write $f$ for the normalized
evaluation induced by $H$ on the left triangle, so that
$h_H(U)=\bits(U)$. Then
\begin{equation}\label{eq:excess}
  h_H(U)\ge \tfrac32 k + 1 + \eta_k,\qquad
  \eta_k=\Delta-\tfrac52+\Delta\log_2(1-q_k),\qquad
  q_k=2^{k-3k/\Delta}.
\end{equation}
In particular, at $k=64$ we have $h_H(U)>97+0.18088$ bits.
\end{theorem}
\begin{proof}
Each of the two three-leg tensors contains an entry equal to one in
the identity block. Projection as in Lemma~\ref{lem:operations} gives
positive values. By Lemma~\ref{lem:diagonal}, $g(\colt(U))\le 2n$, so
$h_g(U)\le c(k+1)$. This is our only upper estimate on the opposite triangle.

Four-leg subtraction obeys $\Phi(X-Y)\le\Phi(X)+\Phi(Y)$.
Fold a direct sum onto the common spaces, negating the second block
in the first factor. Also $\Phi(C_D)=2n$, since the nonzero diagonal
entries can be rescaled to one at a single leg. By \eqref{eq:gram},
subtracting $C_D$ leaves a block permutation of
$C_W\oplus C_W$. Relabelling preserves $\Phi$ and the double sum has value
$2\Phi(C_W)$. Thus the subtraction bound and \eqref{eq:pairing-bound} give
\begin{align*}
  2\Phi(C_W)
   &\le \Phi(C_{U^{\top}U})+2n\\
   &\le 2^{(\bits(U)+h_g(U))/\Delta}+2n .
\end{align*}
Using \eqref{eq:character-price}, move $2n$ to the left. The difference
is $2\cdot2^{3k/\Delta}(1-q_k)$, which is positive since
$0<\Delta<3$ and $k>0$. Taking logarithms gives
\[
  \bits(U)+h_g(U)\ge \Delta+3k+\Delta\log_2(1-q_k).
\]
Subtracting $c(k+1)$ yields \eqref{eq:excess}. The decimal bound
follows from Lemma~\ref{lem:numeric} below.
\end{proof}

\begin{lemma}\label{lem:numeric}
The constant in \eqref{eq:excess} satisfies $\eta_{64}>0.18088$.
\end{lemma}
\begin{proof}
All decimal bounds here are rational. Squaring gives
$2.7320508<\Delta<2.73205081$. Thus $192/\Delta-70\ge0.27686$.
Using $\ln 2>0.6931471803$ gives
$(192/\Delta-70)\ln 2\ge0.1919$. The partial sums of the
exponential series give
\[
  0.012897\cdot64\sum_{j=0}^{4}\frac{0.1919^j}{j!}\ge1,
  \qquad
  0.987103\sum_{j=0}^{3}\frac{0.012981^j}{j!}\ge1.
\]
Since $64q_{64}=\exp(-(192/\Delta-70)\ln 2)$,
the first inequality gives $q_{64}\le0.012897$. The second gives
$\ln(1-q_{64})\ge-0.012981$, so
$\log_2(1-q_{64})>-0.018728$.
Inserting these bounds in \eqref{eq:excess} proves the claim.
\end{proof}

\begin{corollary}[Obstruction to extension]\label{cor:no-extension}
For every $H\in\mathcal H$, the restriction $f$ to the fixed triangle
is a spectral point. It cannot satisfy $f(X)\le(d_1d_2d_3)^{1/3}$
in every format. No such restriction is a singleton quantum functional.
\end{corollary}
\begin{proof}
For the list $U$ the dimension bound gives $h_f(U)\le3k/2+1$
whenever $v_f(U)>0$. At $k=64$ this contradicts
Theorem~\ref{thm:rectangle}.

If the restriction were a singleton quantum functional with weights
$(x,y,\beta)$, its binary wire value would give
$2^{x+y}=2^{2/3}$, hence $x+y=2/3$ and $\beta=1/3$.
By Theorem~\ref{thm:minimum} and Corollary~\ref{cor:dense},
its value on $U$ would be at most $(2n)^{2/3}n^{1/3}$,
since the rank is at most $n$. This gives the same contradiction.
\end{proof}

The existence theorem in \cite[Theorem~1.1]{ATG} supplies systems
to which this obstruction applies. The single list already detects
the obstruction. To separate two realizations with prescribed signs
we need the amplification below.

\section{Amplifying the direction}\label{sec:amplify}

For the single list $U$ we have $r=2^k$, $m=2^{k+1}$,
$\base=3k/2+1$ and $d=3$. Theorem~\ref{thm:transfer} needs an
excess greater than $3+\log_2 3$ to certify a positive jump from
the sparse bound. But $\eta_k<0.233$ for every $k\ge1$, since
$\Delta<2.733$ and the logarithmic correction is negative. Thus
the single-list estimate alone cannot certify that jump.

\begin{proof}[Lower bound in Theorem~\ref{thm:main}]
Fix $k=64$. For each positive integer $a$, use the rational direction
\[
 V=U^{\otimes a},\qquad r=2^{64a},\qquad m=2^{65a}.
\]
An entry of $V$ is a product of entries of $U$. Equality of the two
column labels of $V$ is coordinatewise equality of their $a$ digits.
Hence $\colt(V)$ is the grouped tensor power $\colt(U)^{\otimes a}$
up to local relabelling. Multiplicativity and
Theorem~\ref{thm:rectangle} give
\begin{equation}\label{eq:power}
 h_H(V)=a h_H(U)>97a+0.18088a\qquad(H\in\mathcal H).
\end{equation}
Now use Theorem~\ref{thm:low} at these new dimensions. Here
$\base=97a$ and $L=a$, so the common bound and input gap are
\begin{equation}\label{eq:gain}
 d_a=1+\left\lceil\frac{a+4}{3}\right\rceil,\quad
 \ceiling=97a+c+\log_2 d_a,\quad
 g_a=0.18088a-c-\log_2 d_a .
\end{equation}
For $g_a>0$ the transfer theorem gives $h_H(A+\lambda V)\ge\ceiling+J(g_a)$
at every nonzero complex $\lambda$. Taking the infimum over $\mathcal P$
and using $\sup_{\mathcal L}h_f(A)\le\ceiling$ leaves at least $J(g_a)$
in \eqref{eq:separate}. The family $\mathcal P$ is nonempty by
hypothesis, and the choice $\mathcal P=\mathcal H$ is available by
\cite[Theorem~1.1]{ATG}. No extremum need be attained.

For $a\ge39$ the integer inequality $3d_a<a+10$ gives
$3d_a\le a+9$. Using $\ln x\le x-1$ and $\ln2>33/48$ gives
\[
 \log_2 d_a-4
 =\frac{\ln(d_a/16)}{\ln2}
 \le\frac{a-39}{48\ln2}\le\frac{a-39}{33}.
\]
The last numerator is nonnegative. Centering the estimate at
$a=39$ gives
\[
 g_a\ge 1.55432+(0.18088-1/33)(a-39)
    >1.55+0.15(a-39)=0.15a-4.3>c .
\]
Consequently
\[
 J(g_a)\ge g_a-c=0.18088a-3-\log_2 d_a>0.15a-5.8>0 .
\]
This exceeds every fixed $K$ for all sufficiently large $a$.
The sign and displacement claims follow from Theorem~\ref{thm:transfer}.

Finally $a=64$ gives $d_a=24$ and $g_a>5.49$, since
$3^{200}<2^{317}$ implies $\log_2 24<4.585$.
The inequalities $12^5<2^{18}$ and $2^{10}<11^3$ give
$2^{g_a/c}>12$ and $c\log_2 11>5$. Thus $J(g_a)>5$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:main}]
Fix $\lambda\ne0$ and take any $H\in\mathcal P$. The induced $f$ is
multiplicative. The starting matrix $A$ is uniform and $B=A+\lambda V$
has positive value by the lower-bound proof. The two price sets
are nonempty and bounded on the required sides, as shown there.
Consequently
\[
 \inf_{H'\in\mathcal P} h_{H'}(B)-\sup_{g\in\mathcal L}h_g(A)
 \le h_H(B)-h_H(A)\le L/2=a/2
\]
by \eqref{eq:variation}. Only $A$ needs to be uniform.
Pulling each system back to the fixed triangle proves the family
version. For \eqref{eq:individual}, take the singleton $(H,\tau)$
after perturbation. Before perturbation, $h_{G,\sigma}(A)$ is
at most the local supremum, which gives the lower bound. For the
upper bound apply \eqref{eq:variation} to the two induced evaluations.
\end{proof}

\paragraph{Conclusion.}
The minimum curve determines precisely the sizes and rank increments
of the positive principal blocks. One well-chosen real sample suffices. For unrestricted list sizes
and at most $k$ positive blocks, the optimal number of fixed
rational sample positions is $2k$.
For the two rational realizations $A,B$ in Theorem~\ref{thm:main},
the equal-weight quantum prices agree. By \eqref{eq:individual},
every planar price of $B$ exceeds every planar price of $A$ by
more than $0.15a-5.8$ bits on ordered unit equilateral triangles.
The two systems and triangles can be chosen independently.
Thus the three local rules and multiplicativity alone cannot force
this increase.

\paragraph{Formalization and verification.}
The Lean proofs construct the singleton quantum functional from
finite arrays and derive the spectral and entropy estimates in
Appendix~\ref{sec:cvz-proof}. They include the rational lists and
the trace and norm arguments in the recovery results.
For separation, the proofs derive the comparison from the
placement laws for each system, including the independent choices
in \eqref{eq:individual}. The rectangle argument needs no Gaussian
formula. To show that the full family is nonempty, the Lean proof
applies the existence theorem of \cite{ATG,OAILean} over $\C$.

The source of this version (A, v1.1.1) is in
\url{https://github.com/ixixi/atg-papers}.
The index \texttt{FORMALIZATION.md} matches paper labels to
declarations. The verification instructions in \texttt{checks/A}
give the pinned dependencies and the commands to inspect the types,
proof terms and axiom dependencies.

\paragraph{AI assistance.}
AI systems proposed candidate results and contributed to drafting,
formalization and checks of the mathematics and exposition.

\appendix
\section{The singleton quantum functional}\label{sec:cvz-proof}

We give a finite-dimensional proof of the properties of the singleton
quantum functional used in Section~\ref{sec:entropy}. For the original
formulation and spectral properties see
\cite[Definitions~3.15--3.16, Theorems~3.19 and~3.30,
Corollary~3.31]{CVZ}. We also prove the support estimate needed for
labelled lists, a case of \cite[Theorem~3.34]{CVZ}. The key step is to
find local unitary coordinates and three probability vectors that give
a sharp upper bound on every local image. This step is related to the
support formula of \cite[Theorem~I.1]{SDW}.

Fix nonnegative weights $\theta=(x,y,\beta)$ summing to one. Use
natural logarithms, $H(p)=-\sum_i p_i\ln p_i$ with zero terms
omitted, and write
\[
 S_\theta(p,q,r)=xH(p)+yH(q)+\beta H(r).
\]
The first marginal of an array $T$ has entries
$\sum_{j,k}T_{ijk}\overline{T_{i'jk}}$. The other marginals are
defined cyclically. Each has trace $\|T\|^2=\sum_{i,j,k}|T_{ijk}|^2$.
An isometry on one factor preserves the other two marginals, so local
unitaries can diagonalize all three at once.

Call $T$ a state with probabilities $p,q,r$ if it has norm one and
its marginals are diagonal with these entries. Let $Q(X)$ be the
supremum of zero and all $\exp S_\theta(p,q,r)$ for states obtained
from $X$ by three linear maps to arbitrary finite-dimensional spaces.
Then $Q(0)=0$ and $Q$ is monotone by composition. For $X\ne0$,
write $F(X)$ for the same supremum with the maps required to be
square and invertible. Normalizing and diagonalizing gives
$0<F(X)\le Q(X)$. In particular $\ln F(X)$ is the supremum of the
weighted entropies of the normalized marginal spectra over invertible
local changes of coordinates. We will show $Q(X)=F(X)$.

\paragraph{An upper bound on every image.}
Suppose probability vectors $p,q,r$ satisfy, whenever $X_{ijk}\ne0$,
\begin{equation}\label{eq:cvz-cost}
 p_iq_jr_k>0,\qquad
 -x\ln p_i-y\ln q_j-\beta\ln r_k\le L.
\end{equation}
We claim $Q(X)\le \exp L$. In particular uniform probabilities give
the finite upper bound $d_1^x d_2^y d_3^\beta$ for a nonzero array
of dimensions $d_1,d_2,d_3$. Equality holds if all three marginals
are positive multiples of the identity, by normalizing $X$.

Take a state $T=(A\otimes B\otimes C)X$. If $A$ has column set $I$
and row set $D$, embed its range space in $\C^{I\sqcup D}$ by the
$D$ coordinates. Append zero columns indexed by $D$ and extend $p$
by zeros there. Order the columns by decreasing extended probability
$\tilde p$, breaking ties arbitrarily. Apply Gram--Schmidt in this
order, filling the positions of dependent columns with an orthonormal
basis of the orthogonal complement of the column span. Writing the
embedded output in this basis gives an isometry $U$ with
\[
 (UA)_{\ell i}\ne0 \quad\Longrightarrow\quad \tilde p_\ell\ge p_i .
\]
Do the same for $B,C$, obtaining $V,W$. A nonzero entry of
$Z=(U\otimes V\otimes W)T$ has a nonzero summand from the support of
$X$. Thus \eqref{eq:cvz-cost} holds for $Z$ with the extended
probabilities.

If the first marginal of $T$ has diagonal $s$, that of $Z$ has
diagonal $s'_\ell=\sum_i|U_{\ell i}|^2s_i$. The squared moduli have
column sums one and row sums at most one. Concavity of $-t\ln t$
with the missing weight placed at zero gives $H(s')\ge H(s)$.
The two other diagonals obey the same inequality. Now average
\eqref{eq:cvz-cost} for $Z$ against $|Z_{\ell mn}|^2$. Its three
marginals as a probability law are the three diagonals just computed.
Gibbs' inequality $H(s')\le-\sum_{s'_\ell>0}s'_\ell\ln\tilde p_\ell$
and its two counterparts bound the score of $T$ by $L$, as claimed.

\paragraph{A minimum with prescribed exponents.}
Fix $X\ne0$ and positive real numbers $a,b,c$. Put
$D_a(p)=\operatorname{diag}(p_i^{a/2})$. Minimize $\|Y\|^2$ subject to
\begin{equation}\label{eq:cvz-min}
 Z=(U\otimes V\otimes W)X
   =(D_a(p)\otimes D_b(q)\otimes D_c(r))Y ,
\end{equation}
where $U,V,W$ are unitary and $p,q,r$ are nonnegative vectors,
each of sum at most one. Uniform probabilities give a feasible
point. The constraints are closed and each bounded sublevel is
compact. Write $d>0$ for the minimum and put $T=Y/\sqrt d$ at a
minimizer. We show that $T$ is a state with probabilities $p,q,r$.

Set $B=(D_a(p)\otimes 1\otimes 1)T$ and suppress the other two factors
in maps acting only on the first. If $SB=D_a(s)R$ with $S$ unitary,
$s\ge0$ and $\sum_j s_j\le1$, then $\|R\|^2\ge1$. Indeed, replacing
$U,p,Y$ by $SU,s,\sqrt d\,R$ in \eqref{eq:cvz-min} gives another
feasible point. Write the first marginal of $B$ as
$E\operatorname{diag}(m)E^*$ with $E$ unitary. For the first
marginal diagonal $t$ of $T$ we have
\[
 w_{ij}=|E_{ij}|^2,\qquad
 \sum_j w_{ij}m_j=p_i^a t_i,\qquad \sum_i t_i=1.
\]
Set $s_j=m_j^{1/(a+1)}$. For $p_i>0$, weighted arithmetic--geometric
mean gives
\[
 (a+1)s_j\le m_j/p_i^a+a p_i ,
\]
with equality exactly when $m_j=p_i^{a+1}$. Average in $j$ to get
\begin{equation}\label{eq:cvz-row}
 (a+1)\sum_jw_{ij}s_j\le t_i+a p_i .
\end{equation}
For $p_i=0$ the left side vanishes, since $w_{ij}>0$ then forces
$m_j=0$. Summing in $i$ gives $\sum_j s_j\le1$ by double
stochasticity. Factor $E^*B=D_a(s)R$ by dividing the nonzero
slices and keeping the zero slices zero. Their squared norms in $R$
are $s_j$, so $1\le\|R\|^2=\sum_j s_j\le1$.

Consequently every row in \eqref{eq:cvz-row} is an equality. For
$p_i=0$ this gives $t_i=0$. For $p_i>0$ it gives $m_j=p_i^{a+1}$
whenever $E_{ij}\ne0$, hence $t_i=p_i$. In particular
$E\operatorname{diag}(m)=\operatorname{diag}(p_i^{a+1})E$.
The first marginal of $B$ is diagonal. Undoing the scaling on the
positive coordinates shows that the first marginal of $T$ is
$\operatorname{diag}(p)$, since every remaining slice of $T$ is
zero. Cyclically the other two marginals have the required form.
In particular all three vectors sum to one. Replacing each zero
diagonal scaling by one leaves \eqref{eq:cvz-min} unchanged. We can
therefore obtain $T$ from $X$ by invertible local maps.

\paragraph{A sharp bound in a single choice of bases.}
The law $\mu_{ijk}=|T_{ijk}|^2$ has marginals $p,q,r$. On its
support, $|Z_{ijk}|^2=d\,p_i^a q_j^b r_k^c\mu_{ijk}$. Applying
Gibbs' inequality to $\mu$ and $|Z_{ijk}|^2/\|X\|^2$ gives
\[
 \ln d-aH(p)-bH(q)-cH(r)
 =\sum_{\mu_{ijk}>0}\mu_{ijk}\ln\frac{|Z_{ijk}|^2}{\mu_{ijk}}
 \le\ln\|X\|^2 .
\]
For each integer $n\ge0$ take $(a,b,c)=n\theta+(1,1,1)$.
These exponents stay positive even at a zero weight. Using
$\exp S_\theta(p,q,r)\le F(X)$ and $H(p)\le\ln d_1$, and likewise
for $q,r$, gives $d\le M F(X)^n$ with $M=\|X\|^2d_1d_2d_3$.
Thus for every entry
\[
 |Z_{ijk}|^2\le M\min\{1,F(X)p_i^xq_j^yr_k^\beta\}^{\,n},
\]
where a power with zero exponent is one. Here the bound by $M$
itself follows from unitarity.

As $n$ grows, the entrywise power bounds alone give nested
nonempty closed sets in the compact space of unitaries and probability
vectors. One choice works for all $n$. On the support of the
resulting $Z$ we must have $F(X)p_i^xq_j^yr_k^\beta\ge1$.
At a factor of weight zero we may now take uniform probabilities.
This proves \eqref{eq:cvz-cost} for $Z$ with $L=\ln F(X)$. Hence
$Q(X)=Q(Z)\le F(X)$, giving the desired equality. In particular
$Q$ is the singleton quantum functional $Q_\theta$.

\paragraph{Sums and products.}
For two nonzero inputs take the preceding bases separately. Product
probabilities add the bounds in \eqref{eq:cvz-cost} on a tensor
product. For a direct sum with respective values $A,B>0$, assign
the two blocks masses $A/(A+B)$ and $B/(A+B)$ in each probability
vector. The new bound is $\ln(A+B)$ on both blocks because the weights
sum to one. This proves the upper inequalities for products and sums.

Conversely the product of two attainable states has product
probabilities, so its score is the sum of the scores. For states
with scores $\ln u,\ln v$ take their direct sum scaled on the two
blocks by $\sqrt{u/(u+v)}$ and $\sqrt{v/(u+v)}$. This is attainable
by block diagonal maps. With $\lambda=u/(u+v)$ its score is
\[
 \lambda\ln u+(1-\lambda)\ln v+H(\lambda,1-\lambda)=\ln(u+v).
\]
Taking suprema proves the reverse inequalities. Products with zero
vanish and a zero summand can be inserted or removed by local maps.

\paragraph{The support estimate for lists.}
Assume $\alpha=x+y>0$ and $\beta>0$. For the square coordinate matrix $W$ of Section~\ref{sec:entropy}
with $\colt(W)\ne0$, choose a
probability matrix $P$ on the nonzero entries of $W$ maximizing
$L=\alpha H(v)+\beta H(w)$, where $v,w$ are its column and row sums.
A maximizer exists by compactness and continuity. Fix any allowed
entry $(i,j)$ and vary $P$ toward the point mass there, with mixing
parameter $t\ge0$. For any real $M$ let $c_M(u)=-\ln u$ for $u>0$
and $c_M(0)=M$. At coordinates initially zero replace $-u\ln u$ by
$(M-1)u$, which is a lower bound for all sufficiently small $u\ge0$.
The modified objective agrees at $t=0$ and has nonpositive right
derivative there. For the column entropy its derivative is
$\sum_\ell(c_M(v_\ell)-1)(\mathbf1_{\ell=j}-v_\ell)
=c_M(v_j)-H(v)$. The row entropy gives the analogous expression, so
\[
 \alpha c_M(v_j)+\beta c_M(w_i)\le L .
\]
Since $M$ is arbitrary and both weights are positive, $v_j,w_i>0$.
Thus \eqref{eq:cvz-cost} holds on every $(j,j,i)$ in the support of
$\colt(W)$ with probabilities $v,v,w$. This gives \eqref{eq:support}.

\section{The normalization at the sites used here}\label{sec:sites}

We describe the passage from an ordinary spectral system to the
prices used in Section~\ref{sec:rectangle}. For a tensor $X$ with
a finite list of legs $I$, let $H(X;p)$ denote its bit price when
leg $i$ is placed at $p_i$. Coincident legs are grouped at each
site. We write $\delta(S)$ for the price of the common binary
index on a finite set $S$.

\paragraph{Compatibility.}
The only initial conditions are the binary wire law and ordinary
spectrality with compatibility. More explicitly, at each finite
set $S$ of at least two distinct sites, take a positive scale $c_S$
and a normalized spectral point $\varphi_S$. For every placement
$p:I\to S$ and nonzero $X$, require
\[
 H(X;p)=c_S\log_2\varphi_S(X_p),
\]
where $X_p$ groups the legs in each fiber and inserts a trivial
leg at any unused point of $S$. This must hold in every containing
set. The binary wire price is its Euclidean length. We adopt the
formal convention of setting the log price at zero to zero in this
description. Its multiplicative value is always zero.
The common binary index gives $c_S=\delta(S)$.

These conditions already give the transport and diameter bounds
used in the placement results of \cite{OAILean}. Group both
placements into a common finite set containing at least two points.
A leg of dimension $d_i$ can be relocated from $p_i$ to $q_i$ by
contraction with a $d_i$-wire. Summing the costs and reversing the
relocations gives
\[
 |H(X;p)-H(X;q)|\le\sum_i d(p_i,q_i)\log_2 d_i .
\]
Projection of the common binary index onto any pair yields a
wire, so $\delta(S)\ge\operatorname{diam} S$. A nonzero tensor
concentrated at one point has price zero. Conversely, the
placement laws give the displayed compatibility by grouping into
the distinct sites and using their normalized spectral point.

In particular, one can multiply the values $V$ at two unequal sets
of sites by first adding missing sites with trivial legs. To apply
a product of local maps, collect all indices at each point into a
single coordinate there. Each matrix entry can then depend on the
whole input and output coordinate at that point. A product of
several factors at one point is still just one matrix entry.
This explains why the contractions and local changes used in the
proof work also when auxiliary points coincide.

\paragraph{A triangle.}
The general normalization is known from \cite[Theorem~1.1]{ATG}.
Here are details for the few shapes needed in the proof. We use
the results on placements in \cite{OAILean} that prices are jointly
convex, nonincreasing under degeneration, and that the diagonal
price is monotone under inclusion, submodular on intersecting sets,
and at most the semiperimeter on three points. We also use the label
copying bound there, with exponent $\delta(\{i,j,k\})-d(i,j)$ for
copying a bit from $i,j$ to $k$. This form applies before identifying
the diagonal price.

Let $C(x,y,z)$ denote the price of the three-site excitation
$e_{100}+e_{010}+e_{001}$, writing $e_{abc}=e_a\otimes e_b\otimes e_c$.
Contracting the middle leg against $e_0^*$ gives a wire up to
relabelling. The excitation is a degeneration of a shared bit by
taking the constant term of
$t^{-1}((e_0+t e_1)^{\otimes3}-e_0^{\otimes3})$. Thus
\[
 d(x,z)\le C(x,y,z)\le\delta(\{x,y,z\})\le w(\{x,y,z\}).
\]
In particular translation does not change $C$, by convexity along
every line of translations and boundedness above there.

We specialize the construction in Liu
\cite[proof of Lemma~3.1, equation~(4)]{Liu} to two triangles.
We keep only three excitation sites in the output. Our four-site
inequality is
\begin{equation}\label{eq:uncross}
 C(x,j,k)+d(i,j)\le C(x,i,j)+C(i,j,k).
\end{equation}
Take the product of the two excitations on the right. At $x,k$
scale $e_1$ by $t\ne0$. At $i,j$ use the following columns in the
order $00,01,10,11$, taking the first bit from the first excitation.
\[
\begin{array}{c|cccc}
 i & e_0 & t^{-1}e_1 & t^{-1}e_1 & 0\\
 j & e_{01} & t^{-1}e_{00} & t e_{11}-t^{-1}e_{00} & e_{10}
\end{array}
\]
On expanding the nine terms, the negative powers cancel. Write
the output indices as $(a,b,(c,v),d)$ at $(x,i,j,k)$. In the
constant term $b=v$ and the tensor on $(a,c,d)$ in each block $b$
is $e_{100}+e_{010}+(2b-1)e_{001}$. Copy $b$ to $k$ and correct
the sign there when $b=0$ and $d=1$. This yields the excitation on
$x,j,k$ times a bit at $i,j,k$. Subtracting the cost of copying
from the value of this bit proves \eqref{eq:uncross}.

Following Liu's use of translated rectangles, we form a strip of
parallelograms, keeping only the left endpoint and the latest pair
of vertices. Put $h=C(x,y,z)$, $l=w(\{x,y,z\})$, $v=z-x$, $u_n=x+nv$ and
$w_n=y+nv$. Figure~\ref{fig:strip} shows the step from $n$ to $n+1$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\coordinate (x) at (0,0);
\coordinate (y) at (.8,1.65);
\coordinate (z) at (2.4,0);
\coordinate (u) at (7.2,0);
\coordinate (w) at (8,1.65);
\coordinate (v) at (9.6,0);
\coordinate (s) at (10.4,1.65);
\draw[thin] (x)--(y)--(w)--(s)--(v)--(x) (y)--(z);
\draw[thin,densely dotted] (z)--(3.2,1.65)--(4.8,0)--(5.6,1.65)--(u);
\draw[thick] (u)--(w)--(v);
\draw[thick,dashed] (x)--(w);
\draw[thick] (x)--(s);
\draw[->] (7.2,-.65)--(9.6,-.65) node[midway,below] {$z-x$};
\node[left] at (x) {$x$};
\node[above] at (y) {$y$};
\node[below] at (z) {$z$};
\node[below] at (u) {$u_n$};
\node[above] at (w) {$w_n$};
\node[below] at (v) {$u_{n+1}$};
\node[above] at (s) {$w_{n+1}$};
\foreach \q in {x,y,z,u,w,v,s}{\fill (\q) circle (1.7pt);}
\end{tikzpicture}
\caption{One step along the strip. Start with the triangle
$x,u_n,w_n$. Across the edges $u_nw_n$ and $w_nu_{n+1}$,
apply \eqref{eq:uncross} first with the translated copy of $x,y,z$
and then with the other half of the parallelogram. The new triangle
is $x,u_{n+1},w_{n+1}$. The arrow is the translation vector.}
\label{fig:strip}
\end{figure}

Apply \eqref{eq:uncross} twice, to the quadruples
$(x,u_n,w_n,u_{n+1})$ and $(x,w_n,u_{n+1},w_{n+1})$.
The two small triangles cost $h$ and at most $l$, respectively.
Thus $C(x,u_n,w_n)$ increases by at most
$h+l-d(x,y)-d(y,z)$ per step. The bounds at the endpoints give
\[
 n d(z,x)-d(x,y)\le C(x,u_n,w_n)
 \le d(x,y)+n\bigl(h+l-d(x,y)-d(y,z)\bigr).
\]
This forces $h\ge l$, proving equality throughout the two upper
bounds for $C$. In particular a three-site diagonal costs $l$.

\paragraph{The rectangle.}
Name the upper left, lower left, upper right and lower right corners
$A,B,C,D$ in that order. Suppress braces in $\delta$ and $w$.
Submodularity gives
\[
 \delta(ABCD)\le w(ABD)+w(ACD)-d(A,D)=1+\sqrt3 .
\]
For the reverse inequality take a point $E$ on the vertical axis
above the center. By inclusion and submodularity,
\[
 w(BDE)\le\delta(ABCDE)
 \le\delta(ABCD)+w(ACE)-d(A,C).
\]
In the coordinates with center $(0,1)$, take $E=(0,T)$ with
$T=2+1/\varepsilon$. Then $d(B,E)=d(D,E)\ge T-1/2$ and
$d(A,E)=d(C,E)=d_T\le T-3/2+\varepsilon/2$ by the estimate in
Lemma~\ref{lem:cut-price}. This gives the matching lower bound as
$\varepsilon\downarrow0$. Adjoining the center $O$ does not
change the price. Indeed $\delta(ADO)=d(A,D)=\delta(AD)$, so
submodularity for $ABCD$ and $ADO$ gives the upper bound and
inclusion gives the lower bound.

\paragraph{Changing the triangle.}
The fixed coordinates of Section~\ref{sec:rectangle} impose no
restriction on the orientation of a system. In the coordinates
with center $(0,1)$, send a point $(s,t)$ to
\[
 z+\left(-\frac{s}{\sqrt3}+t-1\right)(x-z)
  +\left(-\frac{s}{\sqrt3}-t+1\right)(y-z),
\]
where $x,y,z$ are any ordered unit equilateral triangle. The vectors
$x-z,y-z$ have length one and inner product $1/2$. Expanding the
squared distance shows that this map is an isometry sending the
two left corners and the center to $x,y,z$, respectively.
Pulling a system back by the map gives another compatible
system. Thus a nonempty family of pairs of systems and triangles
has the same set of prices on each input as a nonempty family
of systems on the fixed triangle. This argument does not assume
that the pullback preserves the original system.

\end{document}